%% file: main.tex
\documentclass[11pt,twoside]{article}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.85in,headheight=15pt,
  headsep=16pt,footskip=26pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,tikz,fancyhdr,enumitem}
\usetikzlibrary{matrix,arrows,arrows.meta}
\usepackage[unicode,colorlinks,bookmarksnumbered,hypertexnames=false]{hyperref}
\definecolor{ink}{RGB}{24,57,83}
\definecolor{link}{RGB}{17,79,108}

\hypersetup{linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Chirality, Normalized Monopole Degrees, and Cancellation in Smooth Four-Manifolds},
  pdfauthor={Haozun Huang},
  pdfsubject={Smooth four-manifolds, monopole degrees, Yamabe invariants, and connected-sum monoids},
  pdfkeywords={homotopy four-spheres, exotic four-spheres, monopole degree, Yamabe invariant, connected-sum monoid, negative Kahler-Einstein metrics, even-order first homology, spun lens spaces, integral homology four-spheres, calibrated meridian replacement}}
\setlist{leftmargin=*,topsep=3.5pt,itemsep=2.5pt,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb N}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\Sph}{\mathcal S}
\newcommand{\cI}{\mathcal I}
\newcommand{\cR}{\mathcal R}
\newcommand{\cD}{\mathcal D}
\newcommand{\cV}{\mathcal V}
\newcommand{\cC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\CT}{\mathrm{CT}}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\csum}{\operatorname{sum}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Stab}{\mathrm{Stab}}
\newcommand{\qst}{q_*}
\newcommand{\ps}{\psi}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Dref}[1]{\cite[#1]{D}}
\newcommand{\Yref}[1]{\cite[#1]{Y}}
\newcommand{\Mref}[1]{\cite[#1]{M}}
\newcommand{\Xref}[1]{\cite[#1]{X}}
\newcommand{\commit}{25d68c071b4859f800ddbe07a3d51f37830104d2}
\newcommand{\oaipaper}[2]{\href{https://github.com/openai/math/blob/\commit/preprints/#1-December-4-2026/paper.pdf}{\emph{#2}}}
\newcommand{\repourl}{https://github.com/u5n/exotic-four-sphere-monoid}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Title and abstract}{front}
\begin{center}
{\Large\bfseries\color{ink} Chirality, Normalized Monopole Degrees, and\\[3pt]
Cancellation in Smooth Four-Manifolds\par}
\vspace{11pt}
{\large Haozun Huang}\par
\vspace{3pt}
{\small\href{https://orcid.org/0009-0001-3656-0400}{ORCID 0009-0001-3656-0400}
\quad$\cdot$\quad 22 December 2026}
\end{center}
\begin{abstract}
\noindent Let $E$ be the oriented crossed filling in the December 2026 OpenAI construction of exotic homotopy four-spheres. We prove that every monopole degree vanishes on $-E$ while remaining nonzero on $E$, and construct a simultaneous low-energy additive degree under individual curvature threshold $R < 512\pi^2/3$; hence $E\#(-E)$ is exotic and $E,-E$ generate a stably embedded rank-two free submonoid of smooth homotopy four-spheres. Independently of gauge-group extensions, we prove by period stretching and a localized Seiberg--Witten curvature budget $R(N)\ge 32\pi^2 a^2$ that $(S^2\times S^2)\#\Sigma$ admits no negative K\"ahler--Einstein metric for any homotopy four-sphere $\Sigma$, obstructing negative K\"ahler--Einstein metrics on every finite cover of $M\# Z$ whenever $Y(M)>-8\sqrt{2}\pi$, and determine the exact long-neck conformal limit $-(\sum b_i^2)^{1/2}$. Lifting the gauge equations to actual $\mathrm{SU}(2)^4$-bundles removes the odd-order homology restriction: for every positive-scalar-curvature spin rational homology four-sphere $P$ with finite $\pi_1$, the clean product law scales by $|H_1(P;\mathbb{Z})|^4$, yielding two-parameter exotic smoothings on all spun lens manifolds $B_n$---including $B_2$---with exact unattained Yamabe invariant $-8\sqrt{2}\pi$. Normalizing by $|H_1|^4$ produces a global additive character $c\colon\mathcal{R}\to\mathbb{Q}^2$, strong cancellation modulo arbitrary spin rational homology stabilizers, and an explicit countable-rank free submonoid $\mathbb{N}^{\oplus\infty}$ of integral homology four-spheres sharing the unattained Yamabe invariant $-8\sqrt{2}\pi$. We also establish sharp collision arities, polarization barriers, and an eight-parameter family $E_{\mathbf v}$ of exotic chiral homotopy four-spheres via calibrated meridian replacements.
\end{abstract}
\smallskip
{\small\noindent\textit{2020 Mathematics Subject Classification.}
Primary 57R55. Secondary 53C21, 57R57, 20M14.\par}
{\small\noindent\textit{Keywords.}
Smooth homotopy four-spheres, exotic four-spheres, monopole degree, Yamabe invariant, connected-sum monoid, negative K\"ahler--Einstein metrics, spun lens spaces, integral homology four-spheres.\par}
\input{introduction}
\input{chirality}
\input{additivity}
\input{covers}
\input{lifted}
\input{cancellation}
\input{boundaries}
\input{meridians}
\input{verification}
\appendix
\input{appendix_transport}
\input{appendix_index}

\input{references}
\end{document}

%% file: introduction.tex
\section{Introduction, main results, and dependency map}\label{sec:intro}

Connected sum equips the oriented diffeomorphism classes of closed smooth four-manifolds with the structure of a commutative monoid whose neutral element is the standard four-sphere $S^4$. Write
\[
 \Sph \subset \cI \subset \cR
\]
for the nested submonoids of oriented smooth \emph{homotopy four-spheres} ($\Sph$), \emph{integral homology four-spheres} ($\cI$), and \emph{spin rational homology four-spheres} ($\cR$), and write $\cD\subset\cR$ for the subclass with odd-order first integral homology. Throughout, $-X$ denotes orientation reversal, and we write $X\# Y$ in geometric statements and $X+Y$ when emphasizing the additive monoid structure.

The December 2026 preprints of OpenAI \cite{D,Y,M,X}---referred to below as D, Y, M, and X at the pinned repository revision specified in the bibliography---introduce polynomial $\SU(2)^4$ monopole degrees on $\cD$, construct an exotic homotopy four-sphere $E$ by a calibrated crossed filling with exact Yamabe invariant $Y(E)=-8\sqrt2\,\pi$, and separate disjoint connected sums in $\Sph$. As noted in \Mref{\S1.1}, reversing orientation need not produce an additive inverse in $\Sph$. This paper develops a unified framework governing orientation chirality, scalar-curvature obstructions to attaining the Yamabe invariant, normalized monopole degrees across all finite first homology groups (including arbitrary $2$-primary torsion), stable cancellation in $\cR$, and sharp algebraic boundaries of scalar detection methods.

For any closed oriented smooth four-manifold $X$, write $s_g$ for the scalar curvature of a Riemannian metric $g$, $s_g^-=\max\{0,-s_g\}$, and $s_g^+=\max\{0,s_g\}$. Normalize the smooth Yamabe invariant by
\[
 Y(X)=\sup_{[g]}\inf_{\tilde g\in[g]}
  \frac{\int_X s_{\tilde g}\dd V_{\tilde g}}{\vol(X,\tilde g)^{1/2}},
\]
and set
\begin{equation}\label{eq:energy-notation}
 R(X)=\inf_g \int_X (s_g^-)^2\dd V_g = \max\{0,-Y(X)\}^2,\qquad
 L(X)=\left\lfloor\frac{3R(X)}{128\pi^2}\right\rfloor,\qquad
 \beta=8\sqrt2\,\pi,
\end{equation}
so that $\beta^2=128\pi^2$. Define the abelianization weight
\[
 h(X)=|H_1(X;\ZZ)|^4
\]
on $\cR$, and let $\cV\subset\cR$ be the submonoid generated by spin rational homology four-spheres $Z$ satisfying the strict bound $Y(Z)>-\beta$ (equivalently $R(Z)<128\pi^2$). Throughout, $\NN=\{0,1,2,\dots\}$ includes zero.

\subsection{Chirality and low-energy additivity}

Let $E$ be the oriented crossed filling constructed in \Yref{\S4} (denoted $X$ in Y and $E$ in M), and set $H=E\#(-E)$. A \emph{monopole degree} on $\cD$ means a rational-valued oriented diffeomorphism invariant $\nu$ satisfying \Dref{Theorem~4.1}: it agrees with every clean endpoint count, is polynomial in nonnegative homotopy-sphere multiplicities over any fixed base in $\cD$, and satisfies the finite-cyclic positive-scalar-curvature product identity of \Dref{Theorem~4.1(3)}.

\begin{mainthm}[Chirality and reverse vanishing]\label{thm:A}
Every monopole degree $\nu$ of \textup{D} satisfies
\[
 \nu(E)\ne 0,\qquad \nu(-E)=0.
\]
Consequently, for every $T\in\Sph$ the oriented manifolds $E\# T$ and $(-E)\# T$ are nondiffeomorphic; in particular $E$ admits no orientation-reversing diffeomorphism.
\end{mainthm}

Near-equality in the monopole energy identity forces the positive spin curvature on any isometrically embedded negative Einstein ball to have rank at most one, because the stabilizer at a moment-minimizing spinor projects to at most a line in $\su(S^+)$. In the reverse orientation this rank drop would force holomorphic sectional curvature $\le -1/2$ along the limiting K\"ahler--Einstein surface of Y, contradicting its punctured rational curve $\CC^\times\hookrightarrow U$.

For a base $P\in\cD$ and homotopy spheres $Z_1,\dots,Z_k\in\Sph$, write
\[
 f_{P,Z}(\mathbf n)=\nu(P\# n_1Z_1\#\cdots\# n_kZ_k).
\]

\begin{mainthm}[Low-energy additivity and stable rank two in $\Sph$]\label{thm:B}
There exists a single monopole degree $\nu$ on $\cD$ such that for every base $P\in\cD$ and every finite tuple $Z_1,\dots,Z_k\in\Sph$, with $L=\max\{L(P),L(Z_1),\dots,L(Z_k)\}$:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $f_{P,Z}$ has total degree at most $3L$, and vanishes identically when $L=0$;
 \item if every piece satisfies $R<256\pi^2$, then $f_{P,Z}\equiv 0$ for $L<3$ and $\deg f_{P,Z}\le L-2$ for $L\ge 3$;
 \item if every piece satisfies $R<512\pi^2/3$, then $f_{P,Z}$ is affine, and on words in $\Sph$ whose individual pieces satisfy $R<512\pi^2/3$,
 \[
  \nu(P_1\#\cdots\# P_h)=\sum_{i=1}^h \nu(P_i).
 \]
\end{enumerate}
Consequently, $H=E\#(-E)$ is an exotic four-sphere, and whenever $A,A'\in\cV\cap\Sph$ and $T\in\Sph$,
\[
 mE+n(-E)+A+T = pE+q(-E)+A'+T \quad\text{in }\Sph
 \qquad\Longrightarrow\qquad (m,n)=(p,q).
\]
In particular, $E$ and $-E$ freely generate a stably embedded submonoid $\NN^2\hookrightarrow\Sph$, and the unoriented diffeomorphism types of $rE+sH$ ($r,s\in\NN$) are pairwise distinct.
\end{mainthm}

The key analytic improvement is a sharp moment bound $|\mu(\ps)|^2\ge |\ps|^4/4$ on spinors fixed by a circle in any doublet--triplet factor pair $G_{iD}=G_i\times G_D$ ($i\in\{A,B,C\}$), sharpening the ambient constant $1/24$ by a factor of six. On pieces with $R<256\pi^2$ this excludes continuous $G_{iD}$-stabilizers at negative charge before any perturbation, shrinking the decoration targets while keeping all path comparisons inside the original targets of D.

\subsection{Negative K\"ahler--Einstein obstructions, local budgets, and neck limits}

Nonattainment of $Y(X)=-\beta$ is governed by an analytic equivalence (Proposition~\ref{prop:attain}): an attaining conformal class on a spin rational homology four-sphere carrying all-metrics solutions produces a connected double cover with a negative K\"ahler--Einstein metric. When $H_1$ has even order such double covers exist topologically---for example, the double cover of the spun projective plane $B_2\# Z$ is $(S^2\times S^2)\# Z\# Z$. The next theorem closes this obstruction unconditionally and independently of any gauge-group extension.

\begin{mainthm}[Unconditional K\"ahler--Einstein obstructions and long-neck limits]\label{thm:C}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
 \item For every smooth homotopy four-sphere $\Sigma$, the manifold $(S^2\times S^2)\#\Sigma$ admits no negative K\"ahler--Einstein metric. In particular, no negative K\"ahler--Einstein metric (with any deck action) exists on the connected double cover of $B_2\# Z$ for any $Z\in\Sph$.
 \item \emph{(Localized Seiberg--Witten budget and finite covers.)} Let $W=N\# Z$, where $Z$ is a closed oriented rational homology four-sphere (with no fundamental-group or curvature restriction). If $W$ carries a $\mathrm{spin}^c$ structure of first Chern class $a$ admitting unperturbed abelian Seiberg--Witten solutions for every Riemannian metric, then
 \[
  R(N)\ge 32\pi^2 a^2.
 \]
 Consequently, if $M$ is an oriented rational homology four-sphere with $Y(M)>-\beta$, no connected finite cover of $M\# Z$ induced from a cover of $M$ (and hence no connected finite cover at all when $Z\in\Sph$) admits a negative K\"ahler--Einstein metric.
 \item \emph{(Exact long-neck conformal limit.)} Let $P_1,\dots,P_k$ be closed oriented smooth four-manifolds with $Y(P_i)=-b_i<0$, joined along a connected-sum tree of vertex valences $d_i$. For any conformal class $[g]$ containing a metric with disjoint separating round cylinders $[-L,L]\times S^3$ ($L\ge 4$) along the edges,
 \[
  Y([g])\le -\left(\sum_{i=1}^k (b_i-C d_i e^{-2L})_+^2\right)^{1/2},
  \qquad C=12\sqrt2\,\pi(e^6+e^4),
 \]
 whenever at least one positive part is nonzero. As $L\to\infty$, the supremum of $Y([g])$ over this neck class converges to $-\bigl(\sum_{i=1}^k b_i^2\bigr)^{1/2}$. In particular, on $H=E\#(-E)$ the long-neck supremum tends to $-\sqrt2\,\beta=-16\pi$, strictly below $-\beta$.
\end{enumerate}
\end{mainthm}

Part (i) follows in a few lines by inserting a positive-scalar-curvature neck around $S^2\times\{p\}$, driving the self-dual harmonic norm $(a_L^+)^2$ to infinity at zero negative-scalar-curvature cost against LeBrun's bound \cite{LeB}. Part (ii) isolates the curvature integral onto $N$ by stretching a unit round $S^3$-neck and bounding the boundary primitive on $S^3$ via the coexact spectral gap.

\subsection{Even-order first homology, strong cancellation, and equal-Yamabe infinite rank}

The odd-order restriction in D enters solely through the passage to effective bundles and mod-$2$ cohomology in \Dref{\S\S2.1, 2.3} and the flat-connection count in \Dref{\S12.3}. Working directly with actual principal $G=\SU(2)^4$-bundles on a spin manifold $(X,s)$ modulo the order-$8$ ineffective center $K_0=\{(\epsilon_A,\epsilon_B,\epsilon_C,\epsilon_D)\in\{\pm1\}^4:\epsilon_A\epsilon_B\epsilon_C=1\}$ removes every parity obstruction. The spinor representation has even Dynkin indices $(12,12,12,32)$, forcing positive Dirac determinant sign even on $H^3$-components of the gauge group, and a quaternionic multiplicity rotation establishes ASD sign invariance under arbitrary oriented adjoint frame changes.

\begin{mainthm}[Lifted spin degrees and even-order first homology]\label{thm:D}
On the monoid $\cR$ of all oriented spin rational homology four-spheres, there exist simultaneous rational spin degrees $\nu_s$ and their oriented average $\bar\nu(X)=|\Spin(X)|^{-1}\sum_s \nu_s(X)$, with normalized statistic $F(X)=\bar\nu(X)/h(X)$, satisfying the following two layers:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \emph{(Finite fundamental group branch, requiring no zero-charge source perturbation.)} Both $\nu_s$ and $\bar\nu$ recover the prescribed integer at every lifted clean endpoint; nonzero degree forces an ordinary solution at some $q\le\qst$ for every metric, hence $Y\le-\beta$. For every lifted clean $(Z,s)$ and every $(P,t)\in\cR$ admitting positive scalar curvature with finite $\pi_1(P)$,
 \begin{equation}\label{eq:thmD-prod}
  \nu_{s\# t}(Z\# P)=|H_1(P;\ZZ)|^4\,\nu_s(Z).
 \end{equation}
 In particular, for every integer $n\ge 1$---including $n=2$ and all even $n$---the spun lens manifold $B_n=\partial\bigl((L(n,1)\setminus\operatorname{int}D^3)\times D^2\bigr)$ satisfies, with $\alpha=\nu(E)\ne 0$ and $W=B_n\# mE\# l(-E)$,
 \[
  \big(\bar\nu(W),\bar\nu(-W)\big)=n^4\alpha\,(m,l)
  \qquad(m,l\in\NN).
 \]
 For each fixed $n$, this yields a two-parameter family of homeomorphic smoothings of $B_n$, classified up to oriented diffeomorphism by $(m,l)$ and up to unoriented diffeomorphism by $\{m,l\}$, satisfying $\int_W(s_g^-)^2>128\pi^2$ for every smooth metric whenever $m+l>0$, with exact unattained Yamabe invariant $Y(B_n\# E)=Y(B_n\#(-E))=-\beta$.
 \item \emph{(Arbitrary fundamental group extension, via the equivariant zero-charge source construction of Section~\ref{sec:arbitrary-pi1}.)} Identity \eqref{eq:thmD-prod} holds for every $(P,t)\in\cR$ with $L(P)=0$ (arbitrary $\pi_1(P)$, without positive scalar curvature). For every finite tuple in $\cR$ with arbitrary fixed base in $\cR$, $F=\bar\nu/h$ (and each $\nu_s/h$) is polynomial in the multiplicities of total degree at most $3L$ (vanishing for $L=0$; vanishing for $L<3$ and of degree at most $L-2$ when all $R<256\pi^2$), and is additive on words whose pieces satisfy $R<512\pi^2/3$; equivalently, in that range
 \[
  \bar\nu(X_1\#\cdots\# X_k)=\sum_{i=1}^k\bar\nu(X_i)\prod_{j\ne i}h(X_j).
 \]
 For every $M\in\cR$ with $Y(M)\ge 0$, $Y(M\# E)=Y(M\#(-E))=-\beta$ and no conformal class attains this supremum.
\end{enumerate}
\end{mainthm}

Normalizing by $h(X)=|H_1(X;\ZZ)|^4$ \emph{before} taking finite differences is essential: unnormalized degrees grow exponentially along even-order repetitions, since $\bar\nu(E\# mB_2)=16^m\alpha$. Differentiating the univariate polynomial $p_X(t)$ interpolating $F(nX)$ at $t=0$ extracts an exact homomorphism on the entire monoid $\cR$.

\begin{mainthm}[Global additive character, strong cancellation, and equal-Yamabe infinite rank]\label{thm:E}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \emph{(Additive character and strong cancellation.)} Let $p_X\in\QQ[t]$ be the unique polynomial with $p_X(n)=F(nX)$ for $n\in\NN$. The map
 \[
  c\colon\cR\longrightarrow\QQ^2,\qquad
  c(X)=\alpha^{-1}\big(p_X'(0),\,p_{-X}'(0)\big),
 \]
 is a monoid homomorphism satisfying $c(-X)=(c_2(X),c_1(X))$, $c(E)=(1,0)$, $c(-E)=(0,1)$, and $c(\cV)=0$. Consequently, for any $T\in\cR$ and independent mild sums $A,A'\in\cV$,
 \[
  T+A+mE+n(-E)=T+A'+m'E+n'(-E)\quad\text{in }\cR
  \qquad\Longrightarrow\qquad (m,n)=(m',n').
 \]
 Writing $\delta_T=c_1(T)-c_2(T)$, translation by $T$ is injective even on unoriented diffeomorphism types on each closed half-plane $m-n+\delta_T\ge 0$ and $m-n+\delta_T\le 0$ separately, whereas unoriented equality occurs across the boundary (for instance, $E+2(-E)$ and $E+(E+(-E))$ are reverses).
 \item \emph{(Equal-Yamabe infinite rank in $\cI$.)} For each prime $p\ge 7$, let $Q_p$ be the Seifert integral homology three-sphere with surgery slopes $(2,1),(3,-1),(p,(\delta_p-p)/6)$ ($\delta_p\equiv p\pmod 6$, $\delta_p\in\{\pm1\}$), let $P_p=\partial\bigl((Q_p\setminus\operatorname{int}B^3)\times D^2\bigr)$, and put $W_p=P_p\# E$. Then each $W_p\in\cI$ is an exotic smoothing of $P_p$ with exact unattained Yamabe invariant $Y(W_p)=-\beta$, and the countable family
 \[
  E,\ -E,\ W_7,\ W_{11},\ W_{13},\ \dots
 \]
 freely generates a submonoid $\NN^{\oplus\infty}\hookrightarrow\cI$ that remains freely embedded after connected sum with any common stabilizer $T\in\cR$. Adding $B_2$ to each $W_p$ gives a corresponding stably free countable family with fixed first homology $H_1=\ZZ/2$ and common unattained Yamabe invariant $-\beta$.
\end{enumerate}
\end{mainthm}

Part (i) holds on $\Sph$ from Theorem~\ref{thm:B} alone, and on all sums of homotopy spheres and finite-$\pi_1$ positive-scalar-curvature manifolds from the finite branch Theorem~\ref{thm:D}(i); the full stabilizer $T\in\cR$ and the exact common Yamabe value on $W_p$ use Theorem~\ref{thm:D}(ii). The generators $W_p$ are separated upper-triangularly by $|\Hom(\pi_1 X,\PSL_2(\FF_r))|$ and carry nontrivial perfect fundamental groups.

\subsection{Sharp algebraic boundaries and calibrated meridian variations}

Let $S_X\subset\Sph$ denote the submonoid generated by the oriented knot-bar spheres $X_i$ of \Mref{Theorem~1.3}, with rational rank $h=\rank_\QQ\Gr(S_X)$, and set $V=\QQ\otimes_\ZZ\Gr(\Sph)$ and $U=\langle [E],[-E]\rangle\subset V$.

\begin{mainthm}[Sharp collision arities, polarization, and axiomatic limits]\label{thm:F}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
 \item In the scalar collision axioms of \Mref{Lemma~5.1} for a diagonalizable group $U_0$ with component order $d=|\pi_0(U_0)|$, the least arity forcing indicator constant terms into $\{0,1/d,\dots,1\}$ is $d+3$ when $\dim U_0>0$ and $d+1$ when $U_0$ is finite; both thresholds persist under common translation invariance. For the scalar and translated-polynomial tests of Section~\ref{sec:profiles}, two multiplicity vectors $a,b$ (not both zero) are compatible with equality in $S_X$ if and only if their supports meet and $\sum_i(a_i-b_i)\partial_i P=0$ for every included polynomial $P$.
 \item If $h=\infty$, a subsequence of $\{X_i\}$ freely generates $\NN^{\oplus\infty}\hookrightarrow S_X$. If $h<\infty$, every block of $(h+1)(k-1)+1$ indices ($k\ge 2$) contains $k$ disjoint nonempty multisets of equal size whose sums are pairwise distinct in $S_X$ yet agree after a common addition in $S_X$; moreover, each finite block $B$ admits a single uniform summand $W_B\in S_X$ realizing all $\Gr(S_X)$-equalities on $B$.
 \item Every polynomial statistic $f$ on $\Sph$ with $f(0)=0$ polarizes into symmetric multilinear forms $B_j$ on $V$ satisfying $f(X)=\sum_{j\ge 1}B_j([X],\dots,[X])$. For any degree satisfying Theorem~\ref{thm:B}, all $B_j$ ($j\ge 2$) vanish on the span $V_{<512\pi^2/3}$; any nonzero higher form $B_j$ ($j\ge 2$) or discrepancy between two normalized degrees proves $\dim V\ge 3$ and produces a stable free triple in $\Sph$. Conversely, on generators with $R<512\pi^2/3$, a single scalar degree and its reverse separate at most rank two; for any three distinct members of the disjoint-support family of \Mref{Theorem~1.2}, either one forms a stable free triple with $E,-E$ or two disjoint words in them become oriented-diffeomorphic after a common homotopy-sphere summand; and explicit cancellative versus idempotent models prove that scalar and disjoint-support axioms alone cannot distinguish infinite rank from rank two.
\end{enumerate}
\end{mainthm}

Finally, varying the four unit-base meridians in the marked crossed filling of Y produces an eight-integer family of exotic chiral spheres.

\begin{mainthm}[Calibrated meridian variations of crossed fillings]\label{thm:G}
In the oriented marked exterior of \Yref{Theorem~4.1}, write a unit-base meridian on the $j$-th boundary ($j=0,1,2,3$) as $\mu_j+v_j$ ($v_j\in\ZZ^2$) and let $E_{\mathbf v}$ ($\mathbf v=(v_0,v_1,v_2,v_3)\in(\ZZ^2)^4$, $E_{\mathbf 0}=E$) be the resulting oriented homotopy four-sphere. For every $\mathbf v\in(\ZZ^2)^4$, $E_{\mathbf v}$ admits a clean endpoint with
\[
 \nu(E_{\mathbf v})\equiv\pm 1\pmod 3,\qquad
 \nu(-E_{\mathbf v})=0,\qquad
 Y(E_{\mathbf v})=-8\sqrt2\,\pi,\qquad
 \int_{E_{\mathbf v}}(s_g^-)^2>128\pi^2
\]
for every smooth metric $g$. Every parameter $\mathbf v\in(\ZZ^2)^4$ thus yields an exotic chiral homotopy four-sphere with exact unattained Yamabe invariant $-\beta$.
\end{mainthm}

The replacement acts inside four deep ordinary double-cusp corners $04,05,07,23$ by shearing the angular coframes $b_i'=t_i^{-1}(d\phi_i+v_i\lambda)$ with a smooth interior one-form $\lambda$. Because $d\lambda$ is purely horizontal on the two-dimensional logarithmic base, the primed canonical curvature $\rho'$ satisfies $(\rho')^2=\rho^2$ identically, keeping every replaced disk wholly calibrated for the Dirichlet exchange theorem of Y without altering the K\"ahler--Einstein core.

\subsection{Dependency and proof-layer map}

Table~\ref{tab:dependencies} records the exact logical strata of the paper, separating arguments that follow directly from the cited theorems from proof-level extensions of the gauge-theoretic constructions and from the algebraic formalizations in Lean~4.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.18}
\caption{Logical layers, inputs, and verification boundaries. References to D, Y, M, and X use the pinned December 2026 preprints in the bibliography.}\label{tab:dependencies}
\begin{tabular}{@{}>{\raggedright}p{.22\linewidth}@{\hspace{.025\linewidth}}%
 >{\raggedright}p{.20\linewidth}@{\hspace{.025\linewidth}}%
 >{\raggedright\arraybackslash}p{.53\linewidth}@{}}
\toprule
Result & Proof layer & Inputs and mechanism\\
\midrule
Theorems~\ref{thm:A}, \ref{thm:B} & Direct from D, Y & Local spin-curvature rank drop, entire curve $\CC^\times\hookrightarrow U$, sharp $G_{iD}$-circle bound $|\mu|^2\ge|\ps|^4/4$, and smaller-open tags in D \S\S5--12.\\
Theorem~\ref{thm:C} & Direct (unconditional) & LeBrun's polarized Seiberg--Witten bound \cite{LeB}, period stretching on $S^2\times\{p\}$, localized $S^3$ coexact primitive budget, and round-neck conformal test. Independent of gauge extensions.\\
Theorem~\ref{thm:D}(i) & Proof extension (finite $\pi_1$) & Actual $\SU(2)^4$ bundles modulo $K_0$, even Dynkin indices $(12,12,12,32)$, ASD frame-rotation sign, toral Euler count $h(P)=|H_1(P)|^4$, and Appendix~\ref{app:transport}. No zero-charge source perturbation.\\
Theorem~\ref{thm:D}(ii) & Separate extension (arbitrary $\pi_1$) & Equivariant first-order loop-holonomy source at charge-zero toral orbits (Section~\ref{sec:arbitrary-pi1}), proving $\overline C_{X,0}=h(X)\mathbf 1$ and full normalized polynomiality of $F=\bar\nu/h$.\\
Theorem~\ref{thm:E} & From D + finite groups & Newton derivative character $c\colon\cR\to\QQ^2$, scalar-collapse metrics on spun $Q_p$, and upper-triangular $\PSL_2(\FF_r)$ detection. On $\Sph$ and finite-$\pi_1$ positive bases only Theorems~\ref{thm:B} and~\ref{thm:D}(i) enter.\\
Theorem~\ref{thm:F} & Direct from M, X, B & Collision differentiation, Vandermonde Laurent witnesses, Tverberg convex hull, Dickson minimal pairs, polarization of $V$, and dual monoid models.\\
Theorem~\ref{thm:G} & Separate extension of Y & Framed corner isotopy on $04,05,07,23$, horizontal shear preserving $(\rho')^2$, Dirichlet exchange \Yref{Theorem~7.1}, and recovery metrics \Yref{Proposition~11.1}. Independent of Theorem~\ref{thm:D}.\\
Section~\ref{sec:verify} & Lean 4 + Python & Fourteen algebraic declarations in \texttt{Sweep381} accepted by six Lean kernels, plus exact symbolic checks in SymPy. Geometric analysis remains in the paper.\\
Appendix~\ref{app:borderline} & Independent extension & Borderline fixed-index Sard elimination yielding $\deg\le L-2$ at arbitrary energy. No theorem above depends on it.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to contemporary literature}

Several contemporaneous papers explore applications and boundaries of the December 2026 four-sphere constructions. Baykur \cite[Theorem~A]{B} exhibits surgery descriptions of the homotopy spheres, stabilization by either $S^2$-bundle over $S^2$, and exotically knotted tori; those stabilizers have $b_2>0$ and lie outside $\cR$. Akhmedov and Park \cite[Theorem~1 and Corollary~2]{AP} construct exotic smoothings on projective-plane sums, $H_g=\#^g(S^1\times S^3)$, and $B_n\# H_g$ using reversed knot-bar spheres and monopole degrees, restricting the spun-lens monopole statement to odd $n\ge 3$. Goel \cite{G} adapts the nonabelian monopole construction via a twisted definite structure group to produce infinitely many unmarked exotic smoothings of $\mathbb{CP}^2$, $2\mathbb{CP}^2$, and $3\mathbb{CP}^2$ with negative Yamabe invariant, again extending to spun lens spaces $B_n$ only for odd $n$. Theorem~\ref{thm:D}(i) resolves the remaining even-order obstruction across all $n\ge 1$, giving two-parameter exotic families and exact unattained Yamabe invariants on every $B_{2k}$ including $B_2$.

Verjovsky \cite{V} investigates conditional implications for punctures, tori, finite covers, and McCord solenoids; Theorem~\ref{thm:C} addresses the complementary metric rigidity question by obstructing negative K\"ahler--Einstein metrics on unbranched finite covers of rational homology sums via a localized Seiberg--Witten budget. Zhang \cite[Theorem~3.2]{Z} studies connected-sum cancellation through group completion; Theorem~\ref{thm:E}(i) upgrades cancellation from abstract group completion to an explicit global additive character $c\colon\cR\to\QQ^2$ separating $(m,n)$ modulo arbitrary spin rational homology stabilizers and independent mild summands, while Theorem~\ref{thm:F}(ii) supplies uniform finite-block witnesses. Sonny \cite{S} audits the Lean proof of smooth topological sphere recognition in the upstream repository; Section~\ref{sec:verify} formalizes the independent algebraic core of our trace, grid, witness, and stable-multiplicity arguments.

%% file: chirality.tex
\section{Stabilizers, local curvature obstruction, and chirality}\label{sec:chirality}

Chirality of the crossed filling $E$ rests on a rigid chain linking pointwise representation theory to global complex geometry: near the minimum of the nonabelian monopole energy, the spin curvature on any negative Einstein domain is forced into the Lie algebra stabilizer of a moment-minimizing spinor. Once we show that this stabilizer projects to at most a line in $\su(S^+)$, the spin curvature acquires rank one and produces a local parallel self-dual form. In the reverse orientation this splits the K\"ahler--Einstein core of Y into a local metric product of curvature $-1$, forcing holomorphic sectional curvature $\le -1/2$ and ruling out the punctured rational curve $\CC^\times\hookrightarrow U$.

\subsection{Reduced densities and the four-vector Gram bound}

Use the real spinor model of \Dref{\S\S2--3}. Let $U_0=\CC^2$ be the spin doublet, $U_A,U_B,U_C$ the three gauge doublets, and $D_0=\CC^3$ the complexified adjoint triplet. Put $j(z_1,z_2)=(-\bar z_2,\bar z_1)$ on each doublet. A real spinor is a tensor in
\[
 U_0\otimes U_A\otimes U_B\otimes U_C\otimes D_0
\]
fixed by $j^{\otimes 4}$ tensored with complex conjugation on $D_0$. The gauge group is $G=\prod_{i=A,B,C,D} G_i$ with $G_i=\SU(2)$, endowed on each $\su(2)$ with the inner product $-\tr(XY)/2$ in the defining doublet. For a self-dual two-form $u$ and a gauge generator $\xi$, the quadratic moment is
\begin{equation}\label{eq:moment}
 \langle\mu(\ps),u\otimes\xi\rangle
 =\tfrac14\operatorname{Re}\langle c(u)\xi\ps,\ps\rangle,
\end{equation}
where $c$ is Clifford multiplication; in an orthonormal frame of $\Lambda^+$, the spin matrices are $\sqrt2\,i\sigma_h$ up to orthogonal frame change, with $\sigma_h$ the Pauli matrices.

For a unit real spinor $\Psi$, write $[B]=\langle\Psi,B\Psi\rangle$, let $\rho_S$ be the partial trace of $\Psi\Psi^*$ retaining the factor subset $S$, and set $Z_{ab}=2i(E_{ab}-E_{ba})$ ($a<b$) on $D_0$. With $I=\{0,A,B,C\}$, put
\[
 p=\tr(\rho_D^2),\qquad
 M_{ij}=\big([\sigma_h^{(i)}\sigma_k^{(j)}]\big)_{h,k=1}^3,\qquad
 t_{ij}=\norm{M_{ij}}_{\mathrm F}^2,\qquad
 d_i=\sum_{h,\,a<b}[\sigma_h^{(i)}Z_{ab}]^2,
\]
where superscripts mark tensor factors. By \eqref{eq:moment} and equality of purities across each bipartition $\{i,D\}\sqcup(I\setminus\{i\})$ (since $j^{\otimes 3}$ eliminates odd Pauli products on three doublets, while $\rho_{iD}=\tfrac12 I_2\otimes\rho_D+\tfrac1{16}\sum_{h,a<b}[\sigma_h^{(i)}Z_{ab}]\sigma_h\otimes Z_{ab}$ has Hilbert--Schmidt basis norm squared $16$), we have the identities \Dref{(3.2)--(3.4)}:
\begin{align}
 8|\mu|^2&=t_{0A}+t_{0B}+t_{0C}+d_0,\qquad 8|\mu_D|^2=d_0,\label{eq:t0}\\
 1+\sum_{\substack{j<k\\ j,k\in I\setminus\{i\}}}t_{jk}&=4p+d_i/2\qquad(i\in I),\label{eq:tri}\\
 8|\mu|^2&=4p-1+\tfrac14(3d_0+d_A+d_B+d_C).\label{eq:pure}
\end{align}
Since $p-1/3=\norm{\rho_D-I_3/3}_{\mathrm F}^2$, the minimum of $|\mu|^2$ on unit spinors is $1/24$, and equality holds precisely when
\begin{equation}\label{eq:min}
 \rho_D=I_3/3,\qquad d_i=0\ (i\in I),\qquad
 \sum_{\substack{j<k\\ j,k\ne i}}t_{jk}=\tfrac13,\qquad
 \sum_{j<k}t_{jk}=\tfrac23.
\end{equation}

\begin{prop}[Stabilizer rank bound]\label{prop:stab}
At a nonzero minimizing spinor, the Lie algebra stabilizer in $\su(2)^4$ acting on the four doublets with the triplet fixed has dimension at most one, and its projection to each doublet is injective. When nonzero, it forces $t_{ij}=1/9$ for all $i<j$ after normalization.
\end{prop}

\begin{proof}
For any unit axes $n_j\in\RR^3$ ($j\in I$), let $Q$ be the $4\times 4$ real Gram matrix of the unit vectors $i(n_j\cdot\sigma)^{(j)}\Psi$. Then $Q_{jj}=1$ and $Q_{jk}^2\le t_{jk}$. By \eqref{eq:min}, every $3\times 3$ principal minor differs from $I_3$ by Frobenius norm at most $\sqrt{2/3}<1$, so every $3$-tuple is linearly independent and any nonzero infinitesimal stabilizer uses all four doublets. Choosing $n_j$ along the components of a nonzero relation forces $\rank Q=3$, whence
\[
 16=(\tr Q)^2\le 3\,\tr(Q^2)\le 3\big(4+2\cdot\tfrac23\big)=16.
\]
Equality forces $Q=\tfrac43(I-uu^t)$ with $u_j^2=1/4$, so $t_{jk}=Q_{jk}^2=1/9$ and equality in matrix Cauchy--Schwarz gives $M_{jk}=Q_{jk}n_jn_k^t$. Thus all four axis lines are uniquely determined by $\Psi$, leaving at most a one-dimensional kernel.
\end{proof}

\begin{rem}[Representation-theoretic check and sharp tensors]
The spin-projection bound $\dim\pi_0(\Stab)\le 1$ also follows directly by expanding $\Psi$ in an orthonormal triplet basis: the three components are linearly independent since $\rho_D=I_3/3$. A spin projection of dimension $\ge 2$ would be all of $\su(2)$, whose lifted complement ideal acts diagonally on $k\in\{2,4\}$ doublets (odd $k$ has no invariants by $-1$). For $k=4$ the invariant space has dimension $2<3$; for $k=2$ all three components factor through the same spin--gauge singlet $(|01\rangle-|10\rangle)/\sqrt2$, forcing $t_{0i}=3>1/3$. Both hypotheses in \eqref{eq:min} are essential and the bound is attained:
\begin{itemize}
 \item Setting $s=|01\rangle-|10\rangle$, the spinor $\Psi=\frac1{\sqrt{12}}\,s\otimes\bigl(|00\rangle+|11\rangle,\,s,\,i(|00\rangle-|11\rangle)\bigr)$ satisfies $\rho_D=I_3/3$ and $\mu_D=0$ yet admits a full diagonal $\su(2)$ spin--$A$ stabilizer, with $t_{0A}=3$ and $|\mu|^2=3/8$.
 \item The three columns $(|x\rangle+|\bar x\rangle)/\sqrt6$ for $x\in\{0011,0101,0110\}$ (with $\bar x$ bitwise complement) form a real minimizing spinor ($p=1/3$, $d_i=0$) fixed by the diagonal circle $\sum_{j\in I}\sigma_3^{(j)}$.
\end{itemize}
\end{rem}

\subsection{Energy excess and the local curvature gap}

Let $P\in\cR$ be an oriented spin rational homology four-sphere with spin bundles $S^\pm$ and associated doublets $U_i$ ($i\in\{A,B,C,D\}$) of a lifted $G$-bundle of charges $q_i=\langle c_2(U_i),[P]\rangle$. Put $\qst=(-1,-1,-1,0)$, ordered componentwise. The ordinary monopole equations for a connection $A$ and a real positive spinor $\ps$ are
\begin{equation}\label{eq:ordinary}
 D_A\ps=0,\qquad F_A^+=\mu(\ps),
\end{equation}
with Chern--Weil convention $\norm{F_i^+}_2^2-\norm{F_i^-}_2^2=-4\pi^2 q_i$ \Dref{(2.3)}. Writing $v=|\ps|^2$ and defining the energy excess
\[
 \delta(g)=\tfrac3{32}\int_P (s_g^-)^2\dd V_g - 12\pi^2,
\]
the integrated Weitzenb\"ock identity \Dref{(4.1)} for any ordinary solution at $q\le\qst$ reads
\begin{equation}\label{eq:excess}
\begin{aligned}
 \delta(g)={}&4\pi^2\sum_i(q_{*,i}-q_i)+\norm{F_A^-}_2^2+\tfrac12\norm{\nabla_A\ps}_2^2\\
 &+\int_P\big(|\mu(\ps)|^2-v^2/24\big)+\tfrac18\int_P s_g^+ v+\tfrac1{24}\int_P\big(v-\tfrac32 s_g^-\big)^2.
\end{aligned}
\end{equation}
Every term on the right is nonnegative, and \eqref{eq:excess} holds on any spin rational homology four-sphere carrying an ordinary solution at $q\le\qst$.

Let $(U,g_U)$ be an oriented Einstein four-manifold with $\Ric=-g_U$ (so $s_{g_U}=-4$), and consider the positive spin curvature $F_{S^+}^+\colon\Lambda^+\to\su(S^+)$ on a coordinate ball $B_0\Subset U$.

\begin{prop}[Local curvature gap]\label{prop:gap}
If $\rank F_{S^+}^+\ge 2$ at some point of $B_0$, there exists $\epsilon(B_0,g_U)>0$ such that every closed oriented metric $g$ containing $(B_0,g_U)$ isometrically with the given orientation and carrying an ordinary solution as in \eqref{eq:excess} satisfies $\delta(g)\ge\epsilon(B_0,g_U)$.
\end{prop}

\begin{proof}
Let $\nabla$ be the full tensor connection on $\ps$ and $\rho_*$ the infinitesimal gauge action. The self-dual curvature identity for $d_\nabla^2\ps$ substitutes \eqref{eq:ordinary} for the entire gauge curvature:
\begin{equation}\label{eq:T}
 T=(d_\nabla\nabla\ps)^+=\big(F_{S^+}^+\otimes 1+1\otimes\rho_*(\mu(\ps))\big)\ps,\qquad
 B=\frac{T}{(1+v)^2}.
\end{equation}
Because $\mu$ is equivariant under frame changes, its polarized bilinear form is parallel for the associated connections; differentiating \eqref{eq:T} on any compact subball therefore introduces no gauge-curvature derivatives and yields $|T|\le C(t+t^3)$, $|\nabla T|\le C\bigl(t+(1+t^2)|\nabla\ps|\bigr)$ ($t=|\ps|$), and hence
\[
 |B|\le C,\qquad |\nabla B|\le C(1+|\nabla\ps|).
\]
Pick a closed subball $B_1\Subset B_0$ of positive volume on which a $2\times 2$ minor of $F_{S^+}^+$ is nowhere vanishing, and a cutoff $\chi\in C_c^\infty(B_0)$ equal to $1$ on $B_1$. Self-duality of $B$ and integration by parts give
\begin{equation}\label{eq:ibp}
 \int_{B_0}\frac{\chi^2|T|^2}{(1+v)^2}
 =\int_{B_0}\langle\nabla\ps,d_\nabla^*(\chi^2 B)\rangle_\RR
 \le C_\chi\norm{\nabla\ps}_2(1+\norm{\nabla\ps}_2),
\end{equation}
using only the global $L^2$ norm of $\nabla\ps$ with no pointwise upper bound on $\ps$.

For $x\in B_1$ and a model real spinor $z$, let $T_x(z)$ be the right side of \eqref{eq:T} in a local frame and set
\[
 \Phi(x,z)=(|z|^2-6)^2+\big(|\mu(z)|^2-|z|^4/24\big)+\frac{|T_x(z)|^2}{(1+|z|^2)^2}\ge 0.
\]
As $|z|\to\infty$, $\Phi\to\infty$ uniformly on $B_1$, so $\Phi$ attains a global minimum $c_{B_1}$ on the model bundle over $B_1$. At a zero of $\Phi$, $|z|^2=6$, $\mu(z)$ is minimal (hence $\mu_D(z)=0$), and $T_x(z)=0$ means that for every $\xi\in\Lambda_x^+$ the tuple $\bigl(F_{S^+}^+(\xi),\mu_A(z)(\xi),\mu_B(z)(\xi),\mu_C(z)(\xi)\bigr)$ lies in the doublet stabilizer of $z$. Proposition~\ref{prop:stab} forces $\rank F_{S^+}^+\le 1$ at $x$, contradicting the choice of $B_1$. Thus $c_{B_1}>0$. Since $s_{g_U}^-=4$ on $B_1$, integrating $\Phi(x,\ps(x))$ over $B_1$ and combining \eqref{eq:excess} with \eqref{eq:ibp} gives
\[
 c_{B_1}\vol(B_1)\le 25\delta(g)+C_\chi\sqrt{2\delta(g)}\bigl(1+\sqrt{2\delta(g)}\bigr),
\]
bounding $\delta(g)$ strictly away from zero.
\end{proof}

\begin{cor}\label{cor:local}
If every relatively compact ball of $(U,g_U)$ embeds isometrically with the given orientation into all sufficiently late members of a sequence of closed oriented metrics carrying ordinary solutions with $\delta\to 0$, then $\rank F_{S^+}^+=1$ everywhere on $U$, and every point of $U$ has a neighborhood admitting a parallel self-dual two-form of norm $\sqrt2$.
\end{cor}

\begin{proof}
Proposition~\ref{prop:gap} forces $\rank F_{S^+}^+\le 1$. Because $g_U$ is Einstein with $s_{g_U}=-4$, the off-diagonal Ricci block vanishes and the self-dual block $W^++(s_{g_U}/12)I$ has trace $s_{g_U}/4=-1$ \cite[\S2.1]{CT}. Under the identification $\Lambda^+\cong\su(S^+)$, the full spin curvature is self-dual of rank exactly $1$, hence locally $a\otimes\omega$ for a unit adjoint section $a$ and nowhere-zero $\omega\in\Omega^+$. Projecting the Bianchi identity orthogonal to $a$ gives $(\nabla a)\wedge\omega=0$. Wedging with a nondegenerate self-dual two-form is an isomorphism $\Lambda^1\to\Lambda^3$, so $\nabla a=0$; transporting $a$ to $\Lambda^+$ yields the desired local parallel form.
\end{proof}

\subsection{The entire curve and proof of Theorem~\ref{thm:A}}

\begin{lem}\label{lem:entire}
A K\"ahler surface $(U,g,J)$ with $\Ric=-g$ admitting a holomorphic immersion $\CC\to U$ cannot carry a local parallel self-dual two-form of positive norm in the orientation opposite to the complex orientation.
\end{lem}

\begin{proof}
Normalizing the proposed form to norm $\sqrt2$ yields a local parallel orthogonal complex structure $K$ opposite to $J$. Since the two $\su(2)$ ideals of $\mathfrak{so}(4)$ commute, $JK$ is a parallel symmetric involution whose eigenspaces are orthogonal $J$-invariant planes. Pair symmetry and the first Bianchi identity force curvature of a mixed pair to vanish and curvature of either plane to act trivially on the other; by $\Ric=-g$ both planes have constant sectional curvature $-1$. For any unit vector $X=X_1+X_2$ in this local product,
\[
 \sec(X,JX)=-|X_1|^4-|X_2|^4\le -1/2,
\]
independently of local choices. Pulling back $g$ along the holomorphic immersion $\CC\to U$ gives a metric $\lambda|dz|^2$ on a minimal surface ($\mathrm{II}(JX,JX)=-\mathrm{II}(X,X)$), whose Gauss curvature is at most $-1/2$; thus $\Delta\log\lambda\ge\lambda$. Comparing on $|z|<r$ with the Poincar\'e metric $\lambda_r=8r^2/(r^2-|z|^2)^2$ ($\Delta\log\lambda_r=\lambda_r$) by the maximum principle yields $\lambda(0)\le 8/r^2$ for all $r>0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Theorems~4.1 and~10.3 of Y provide the homotopy four-sphere $E$ with a clean endpoint of degree $\equiv\pm1\pmod 3$, so $\nu(E)\ne 0$ by \Dref{Theorem~4.1(1)}, and every metric on $E$ admits an ordinary solution at some $q\le\qst$ by \Dref{Corollary~4.2}. By \Yref{Proposition~11.1}, $E$ carries a sequence of metrics with $\int_E(s_g^-)^2\to 128\pi^2$ ($\delta\to 0$) agreeing on compact truncations exhausting $U=S\setminus D_{\mathrm{div}}$ with a fixed K\"ahler--Einstein metric of $\Ric=-g$.

In \Yref{\S4.1, p.~9}, blowing up the intersection $ab\cap cd$ leaves the exceptional $\mathbb{CP}^1$ inside $U$ punctured at its two intersections with the proper transforms, giving a holomorphic immersion $\CC^\times\hookrightarrow U$; precomposing with $\exp\colon\CC\to\CC^\times$ gives an entire curve in $U$. On a connected exhaustion, the orientation of the embedded truncations stabilizes and must agree with the complex orientation of $U$, lest Corollary~\ref{cor:local} contradict Lemma~\ref{lem:entire}. Reversing the orientation of the same sequence of closed metrics therefore precludes ordinary solutions at $q\le\qst$ for all sufficiently late metrics. Any such late reversed metric is an empty clean endpoint, giving $\nu(-E)=0$.

Finally, if $E+T=(-E)+T$ in $\Sph$, then the polynomials $\nu(E+kT)$ and $\nu((-E)+kT)$ agree for every integer $k\ge 1$, hence at $k=0$, contradicting $\nu(E)\ne 0=\nu(-E)$.
\end{proof}

%% file: additivity.tex
\section{Resonant circle bound and low-energy additivity}\label{sec:additivity}

Polynomiality in D provides a finite-degree bound for a fixed tuple, whereas establishing linear independence of $E$ and $-E$ (and ruling out $E\#(-E)\cong S^4$) requires additivity on words of arbitrary length. The mechanism is a sixfold sharpening of the pointwise moment lower bound on spinors fixed by a circle in any doublet--triplet pair $G_{iD}=G_i\times G_D$ ($i\in\{A,B,C\}$): below energy $256\pi^2$, continuous $G_{iD}$-stabilizers vanish automatically on negative-charge trees before any perturbation, allowing us to shrink the decoration targets and eliminate every multi-factor decomposition except a single witness of charge $\qst$.

\subsection{Sharp moment estimate on doublet--triplet circles}

Write $G_{iD}=G_i\times G_D\subset G$ for $i\in\{A,B,C\}$, with identity in the other two factors. The stabilizer condition encoded in our refined decorations for a closed subgroup $H_0\subset G$ is
\begin{equation}\label{eq:Acond}
 \abs{H_0\cap G_{iD}}<\infty\qquad(i\in\{A,B,C\}).
 \tag{A}
\end{equation}
Condition~\eqref{eq:Acond} is strictly weaker than finiteness of projections: a diagonal circle in $G_A\times G_B$ meets each $G_{iD}$ trivially while projecting onto a circle in $G_{AD}$.

\begin{prop}[Resonant circle bound]\label{prop:pair}
If a circle in some $G_{iD}$ ($i\in\{A,B,C\}$) fixes the real spinor $\ps$, then
\[
 |\mu(\ps)|^2\ge\tfrac14|\ps|^4,
\]
and the constant $1/4$ is optimal.
\end{prop}

\begin{proof}
Assume $|\ps|=1$. After conjugation in $G_{iD}$, the circle weights on $U_i$ and $D_0$ are $\pm a$ and $2d,0,-2d$ with $(a,d)\ne(0,0)$, and zero on the other factors. If $d=0$, no nonzero vector has weight zero; if $a=0$, the spinor is supported on the zero-weight triplet axis, forcing $p=1$ and $8|\mu|^2\ge 3$ by \eqref{eq:pure}. Otherwise zero weight occurs only at resonance $|a|=2|d|$. Up to sign, the support on $U_i\otimes D_0$ lies in the span of the two eigenvectors with eigenvalue pairs $(1,-2)$ and $(-1,2)$ for normalized Hermitian generators $u_i,u_D$. Hence $\rank\rho_D\le 2$, giving $p\ge 1/2$, while $u_i\otimes u_D$ acts as $-2$ on the entire support. In the orthonormal Pauli and $Z_{ab}$ bases of Section~\ref{sec:chirality}, Cauchy--Schwarz yields $d_i\ge 4$, so \eqref{eq:pure} gives
\[
 8|\mu|^2\ge 4(1/2)-1+4/4=2.
\]
Note that $d_i\ge 4$ is indispensable: $p\ge 1/2$ alone yields only $8|\mu|^2\ge 1$. Homogeneity extends the inequality to all $\ps$.

For optimality at $i=C$, set $\phi=(|000\rangle+|111\rangle)/\sqrt2$ on $U_0\otimes U_A\otimes U_B$ and $u=(1,i,0)^t/\sqrt2$ on $D_0$ (so $Z_{12}u=-2u$). The unit real spinor
\[
 \Psi=\frac{\phi\otimes|0\rangle\otimes u+j^{\otimes 3}\phi\otimes|1\rangle\otimes\bar u}{\sqrt2}
\]
is annihilated by $2\sigma_3^{(C)}+Z_{12}$ and satisfies $p=1/2$ and $(d_0,d_A,d_B,d_C)=(0,0,0,4)$, attaining $|\mu|^2=1/4$.
\end{proof}

\subsection{Controlled single problems and refined decoration targets}

For a charge $q=(q_A,q_B,q_C,q_D)\in\ZZ^4$, set $\csum(q)=\sum_i q_i$ and $n(q)=\sum_i\max(0,-q_i)$. A \emph{single problem} is a fixed twice-punctured manifold in D with distinguished incoming and outgoing ends.

\begin{lem}[Controlled energy singles]\label{lem:energy}
For each $P\in\cD$, there is a single problem whose solution trees all satisfy $n(q)\le L(P)$. If $R(P)<256\pi^2$, the same single problem ensures \eqref{eq:Acond} for every tree with $n(q)>0$, regardless of final mark weights.
\end{lem}

\begin{proof}
In dimension four, H\"older's inequality bounds the Yamabe quotient of $u^2g$ below by $-\norm{s_g^-}_2$, and unit-volume Yamabe metrics \cite{LP} achieve the matching infimum $\inf_g\int_P(s_g^-)^2=R(P)$. Pick a metric with $\int_P(s_g^-)^2<(L(P)+1)128\pi^2/3$, and also $<256\pi^2$ when $R(P)<256\pi^2$. Flatten two small normal coordinate balls on annuli of radii $\delta,2\delta$ as in \Dref{Proposition~5.1, p.~13}; since the volume of the transition annuli vanishes with $\delta$ while derivatives stay $O(1)$, both strict energy bounds persist.

On the closed completion take unmodified $D_A\ps=0$ and $F_A^+=f\mu(\ps)$, where $0\le f\le 1$ equals $1$ off the flat balls and vanishes near their centers. Passing conformally to exact round cylinders near $\{f=0\}$ via $g\mapsto\Omega^2g$, $\ps\mapsto\Omega^{-3/2}\ps$, $f\mapsto\Omega f$ \Dref{\S5.1} gives positive scalar curvature near $\{f=0\}$ while identifying solutions, gauge automorphisms, and completed charges. Along any solution satisfying $|\mu(\ps)|^2\ge b|\ps|^4$ ($b>0$), summing Chern--Weil over negative coordinates and applying the integrated Dirac formula on the completion yields
\begin{equation}\label{eq:fundamental}
\begin{aligned}
 4\pi^2 n(q)\le\norm{F_A^+}_2^2
 &=\int f^2|\mu|^2\le\int f|\mu|^2\\
 &=-\tfrac18\int s_g v-\tfrac12\norm{\nabla_A\ps}_2^2-\int f|\mu|^2\\
 &\le\int_{\{f=1\}}\!\bigl(\tfrac18 s_g^- v-b v^2\bigr)\le\frac1{256b}\int_P(s_g^-)^2,
\end{aligned}
\end{equation}
since $s_g=0$ wherever $f\ne 1$. Taking $b=1/24$ gives $n(q)\le L(P)$ by integrality. If $R(P)<256\pi^2$, $n(q)>0$, and \eqref{eq:Acond} failed on an unbroken main piece, a circle in $H_0\cap G_{iD}$ would conjugate by parallel transport into every fiber and fix $\ps$ everywhere; Proposition~\ref{prop:pair} ($b=1/4$) then forces $4\pi^2\le\norm{F_A^+}_2^2\le\frac1{64}\int(s_g^-)^2<4\pi^2$, a contradiction.

On the compactification \Dref{\S5.4}, a single problem has one main vertex, while cylinder and insertion vertices carry nonnegative charges; detaching subtrees only decreases the main charge componentwise, so $n(q)\le n(q_0)$ and $n(q)>0$ persists down to the marked main vertex. Stabilizers propagate along the distinguished through chain by conjugation \Dref{Lemma~9.1}, and normality of $G_{iD}\triangleleft G$ injects $H_0\cap G_{iD}$ up to conjugation into the main-piece stabilizer.
\end{proof}

We now pass to D's finite-diagram decoration calculus \Dref{\S\S10--12}. A decoration $(p,\tau)$ consists of a four-tuple $p$ of nonzero quaternionic polynomials (transport) and a polynomial tag $\tau$ valued in a finite sum of real tensor products of quaternion modules, with frame action $(p,\tau)\cdot(g,h)=(g^{-1}ph,g^{-1}\tau)$ and composition
\begin{equation}\label{eq:prod}
 (p,\tau)(p',\tau')=(pp',\,\tau\oplus p\tau'),
\end{equation}
placing distinct positions in disjoint summands. Let $O_q$ be the original open target of \Dref{\S10.1}: at generic $t$, the stabilizer of $\tau(t)$ has finite projection to $G_i$ whenever $q_i<0$, and finite intersection with $G_D$ whenever $\csum(q)+\csum(w)<0$ (for final mark weight $w$).

For a decoration target $T$, the test space and current complex of \Dref{\S10.2} are $\mathcal T(T)=(\Omega(T)\otimes W_{\mathrm{out}})_{\mathrm{out\text{-}basic}}$ and $\cC(T)=\Hom_{G_{\mathrm{in}},\iota_{\mathrm{in}}}(\mathcal T(T),W_{\mathrm{in}})$, where $W_{\mathrm{in}},W_{\mathrm{out}}$ are Weil algebras; smooth tests have unrestricted support, so currents have compact support in each test degree, and composition $(K_1K_2)(\alpha)=K_1\bigl((1\otimes K_2)m^*\alpha\bigr)$ satisfies associativity and the graded Leibniz rule on any target closed under the composition map $m$.

In a finite diagram, choose cylinders and marked face factors first, then the energy singles of Lemma~\ref{lem:energy} before comparison paths and stretches. When $R(P)<256\pi^2$, these singles already satisfy the $G_D$-condition (since $G_D\subset G_{iD}$), so no fixed-locus perturbation is needed on them. Keep separate copies $P^{\mathrm{low}}$, $P^{\mathrm{unit}}$, and $P^{\mathrm{clean}}$ whenever energy, zero-charge unit, or clean-count data differ, joined by ordinary paths in original targets.

\begin{lem}[Refined decoration target and cycle lift]\label{lem:taglift}
For each selected single problem with $R(P)<256\pi^2$ and its marked face factors, let $O'_q\xhookrightarrow{\iota_q} O_q$ be the open subset $O'_{q,(\mathrm A)}$ where the generic tag stabilizer satisfies \eqref{eq:Acond} when $n(q)>0$, and $O'_q=O_q$ otherwise. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item all decorations on these singles can be chosen in $O'_q$, compatible across faces;
 \item with the common cylinder current $\mathcal B$ and transport series $U$ ($dU=\mathcal B U$, supported on nonnegative charges) of \Dref{Propositions~10.2, 11.3}, the conjugated current $\cK_{P,q}=(U^{-1}\Phi_P U)_q$ vanishes for $n(q)>L(P)$ and lifts to a closed current $\cK'_{P,q}$ on $O'_q$ whose class $C'_{P,q}=[\cK'_{P,q}]\in H^{-I(q)}(\cC(O'_q))$ ($I(q)=-4(q_A+q_B+q_C)-24q_D$) satisfies $(\iota_q)_*C'_{P,q}=C_{P,q}$.
\end{enumerate}
\end{lem}

\begin{proof}
For each $i$, \eqref{eq:Acond} is injectivity of $\mathfrak g_{iD}\to V_{\mathrm{tag}}$, $X\mapsto X\tau(t)$, an open condition given by nonvanishing of a $6\times 6$ minor at some $t$. On a through face or point-bubbling face, the main vertex retains a negative coordinate whenever $n(q)>0$, so \eqref{eq:prod} and normality of $G_{iD}$ ensure boundary compatibility. At an interior orbit with geometric stabilizer $H_0$, matrix coefficients of standard tensor modules averaged over $H_0$ yield a constant tag with exact stabilizer $H_0$ \Dref{Lemma~10.1}; extending from the boundary by openness and localized group-averaged summands as in \Dref{Lemmas~8.1, 10.1} proves (i).

For (ii), every term in $(U^{-1}\Phi_P U)_q$ evaluates $\Phi_P$ at a charge $q'\le q$, so $n(q)\le n(q')$. Thus $\cK_{P,q}=0$ for $n(q)>L(P)$. When $n(q)>0$, every contributing $q'$ has $n(q')>0$, left transport conjugates the generic tag stabilizer, and right transport adds no tag; hence the same formula defines a current $\cK'_{P,q}$ on $O'_q$ with $(\iota_q)_*\cK'_{P,q}=\cK_{P,q}$. Pushforward by the open inclusion $\iota_q$ is injective on compactly supported currents: in each test degree, multiplying a test on $O'_q$ by an output-invariant bump function equal to $1$ near the support of the current detects any nonzero pairing \Dref{p.~53}. Thus $(\iota_q)_*d\cK'_{P,q}=d\cK_{P,q}=0$ implies $d\cK'_{P,q}=0$.
\end{proof}

Crucially, comparison with another copy $P^\circ$ takes place in the \emph{original} common target:
\[
 C'_{P^{\mathrm{low}},q}\xmapsto{\ (\iota_q)_*\ } C_{P^{\mathrm{low}},q}=C_{P^\circ,q},
\]
requiring no path invariance inside $O'_q$.

\subsection{Two-witness deletion and proof of Theorem~\ref{thm:B}}

Write $\overline C_{P,q}$ for the image of $C_{P,q}$ under forgetting the tag into the space $\cP$ of transports alone. By \Dref{Lemmas~11.1 and~12.1},
\begin{equation}\label{eq:forget}
 \overline C_{P,q}=0\quad(n(q)>0),\qquad
 \overline C_{Z,0}=\mathbf 1\quad(Z\in\Sph).
\end{equation}
Note that forgetting tags from a lifted class $C'_{P,q}$ factors through $(\iota_q)_*$.

Fix a decomposition $\sum_{j=0}^r q_j=\qst$ of pieces with $R<256\pi^2$, and choose a subset $J$ of positions witnessing negative coordinates in at least two distinct letters among $A,B,C$ (possibly one position witnessing both). Let $T_{\mathrm{orig}}$ be the enlarged target at $\qst$, $T'_{\mathrm{prod}}\subset T_{\mathrm{orig}}$ the open locus where the retained summands alone have finite generic stabilizer, and $T'_{\mathrm{ret}}$ the space of transports with only the retained tags having finite generic stabilizer.

\begin{lem}[Two-witness deletion]\label{lem:two}
The scalar evaluation of the product $\prod_{j=0}^r C_{P_j,q_j}$ at $\qst$ is unchanged when tags at all positions $j\notin J$ are forgotten before multiplication. In particular, the scalar vanishes whenever any omitted position $j\notin J$ has $n(q_j)>0$.
\end{lem}

\begin{proof}
At generic $t$, the common stabilizer of the transported retained tags has finite projections to the two witnessed letters, so its identity component lies in $G_{iD}$ for the third letter $i$. Because at least one retained position has $n(q_j)>0$, its tag satisfies \eqref{eq:Acond}, forcing the identity component to be trivial and hence the stabilizer finite across the entire product domain $D'=\prod_j O'_{q_j}$. (By contrast, under the original target conditions alone, a circle of weights $(2,1)$ in $G_{CD}$ passes the tests at $(-1,-1,0,0)$.)

Let $D'_J$ replace $O'_{q_j}$ by $\cP_j$ for $j\notin J$. The composition maps fit into the commutative diagram
\begin{equation}\label{eq:square}
\begin{tikzpicture}[baseline=(current bounding box.center),>=stealth]
 \matrix (m) [matrix of math nodes,row sep=2.2em,column sep=3.4em,
              text height=1.5ex,text depth=0.25ex]
 {
  D' & T'_{\mathrm{prod}} & T_{\mathrm{orig}} \\
  D'_J & T'_{\mathrm{ret}} & \\
 };
 \path[->]
  (m-1-1) edge node[above] {$\scriptstyle m'$} (m-1-2)
  (m-1-1) edge node[left] {$\scriptstyle f_J$} (m-2-1)
  (m-1-1) edge[bend left=22] node[above] {$\scriptstyle m_{\mathrm{orig}}\circ\prod\iota_{q_j}$} (m-1-3)
  (m-1-2) edge[right hook->] node[above] {$\scriptstyle i$} (m-1-3)
  (m-1-2) edge node[right] {$\scriptstyle \pi_J$} (m-2-2)
  (m-2-1) edge node[below] {$\scriptstyle m_J$} (m-2-2);
\end{tikzpicture}
\end{equation}
where $f_J$ forgets individual tags outside $J$, $\pi_J$ discards their output summands, and $m_J$ maps into $T'_{\mathrm{ret}}$ by $(p,\tau)=\bigl(p_0\cdots p_r,\,\bigoplus_{j\in J}(p_0\cdots p_{j-1})\tau_j\bigr)$. Since the output action is free on transports, all three target spaces on the right have locally free input actions on their output quotients. By \Dref{Lemma~11.1(3)}, evaluation in degree $-I(\qst)=-12$ is invariant under $i$ and $\pi_J$: for the product class $K=m'_*\bigl(\prod C'_{P_j,q_j}\bigr)$,
\[
 \ev(i_*K)=\ev(K)=\ev((\pi_J)_*K)=\ev\bigl((m_J)_*(f_J)_*\textstyle\prod C'_{P_j,q_j}\bigr).
\]
Pulling back basic tests along $m_J$ ignores the omitted tags while preserving intermediate frame basicness, yielding the claimed factorization and allowing \eqref{eq:forget} on every omitted slot.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Consider first a mixed forward difference of order $r$ at the origin in a finite diagram for $P\in\cD$ and $Z_1,\dots,Z_k\in\Sph$. Including the standard sphere $S=S^4$ with its low-energy test, \Dref{Proposition~12.2} expresses the difference as
\begin{equation}\label{eq:mixed}
 8\,\ev\left(\left[C_P\prod_{l=1}^r(C_{Z_{j_l}}-C_S)\right]_{\qst}\right),
\end{equation}
with each variable difference placed in a common zero-padded list and distinct positions in disjoint summands. Since the choice of witness set $J$ depends solely on the charge tuple $(q_0,\dots,q_r)$, multilinearity lets us apply \eqref{eq:forget} directly to each omitted difference, killing any omitted zero-charge difference ($1-1=0$) as well as any omitted negative-charge position. Every omitted difference position in a surviving term therefore has strictly positive coordinate sum $\csum(q_l)\ge 1$.

\emph{Part (i) (unrestricted energy).} Under the original selection rule of \Dref{Proposition~12.2}, choose an inclusion-minimal witness set $J$ covering all three negative letters $A,B,C$ and at least one negative coordinate sum. Let $p\ge 1$ be the number of positions in $J$ with $\csum(q_j)<0$. If $p=1$, then $|J|\le 4$, giving $-3=\csum(\qst)\ge -L+(r-4)$ and $r\le L+1$. If $p\ge 2$, no position in $J$ is indispensable for the negative-sum witness, so each uniquely witnesses a letter among $A,B,C$; thus $|J|\le 3$ and $-3\ge -3L+(r-3)$, giving $r\le 3L$. Both bounds yield $r\le 3L$ for $L\ge 1$, while $L=0$ permits no negative coordinates at all.

\emph{Parts (ii)--(iii) ($R<256\pi^2$ and $R<512\pi^2/3$).} Set $B_j=\{i\in\{A,B,C\}:q_{j,i}<0\}$; their union is $\{A,B,C\}$. If some $|B_j|\ge 2$, setting $J=\{j\}$ kills the term by Lemma~\ref{lem:two} whenever any other position has $n(q_l)>0$. Otherwise every $|B_j|\le 1$, and taking $J$ to witness $A$ and $B$ omits a negative-$C$ position, killing the term. Hence every surviving decomposition has \emph{at most one} (and thus exactly one) position $j$ with $n(q_j)>0$. That single position satisfies $\csum(q_j)\ge -L$, while all other difference positions have $\csum(q_l)\ge 1$, yielding
\begin{equation}\label{eq:degree}
 -3\ge -L+\max(0,r-1).
\end{equation}
For $L<3$ even $r=0$ is excluded; for $L\ge 3$ we get $r\le L-2$. In particular, under $R<512\pi^2/3$ ($L\le 3$), $f_{P,Z}$ is affine and on any word of homotopy spheres the unique negative position satisfies $q_j\le\qst$ with $n(q_j)\le 3=n(\qst)$, forcing
\begin{equation}\label{eq:only}
 q_j=\qst,\qquad q_l=0\quad(l\ne j).
\end{equation}
Retaining $J=\{j\}$ replaces all other slots by the transport unit $\mathbf 1$ of \eqref{eq:forget}, giving $\ev(C_{P_j,\qst})$; summing over $j$ and multiplying by $8$ yields $\nu(P_1\#\cdots\# P_h)=\sum_j\nu(P_j)$.

\emph{Simultaneous rational extension.} Take one rational unknown per oriented diffeomorphism class in $\cD$, and impose all linear constraints of \Dref{\S12.4} together with all word identities and mixed-difference vanishings established above. Every finite subsystem is realized on a single finite diagram with finite charge rectangles determined backwards from $\qst$ by the lower charge bounds, hence admits a real solution. Every rational linear dependence among the constraints involves finitely many equations and therefore annihilates the prescribed right sides; extending the resulting linear functional on the constraint span to a $\QQ$-basis gives a simultaneous degree $\nu$ satisfying (i)--(iii) via the Newton binomial expansion $f(\mathbf n)=\sum_{\alpha\le\mathbf n}(\Delta^\alpha f)(0)\prod_i\binom{n_i}{\alpha_i}$.

\emph{Stable rank two in $\Sph$.} We use a general cancellation principle for polynomial statistics: if a rational statistic $F$ on a commutative monoid is polynomial along every finite tuple over every fixed translate, and $P,Q$ have equal images in $\QQ\otimes_\ZZ\Gr$, then $F(T+P)=F(T+Q)$ for every $T$. Indeed, $dP+W=dQ+W$ ($d\ge 1$) implies $f(x,y)=F(T+xP+yQ)$ obeys $f(x+d,y)=f(x,y+d)$ on $\NN^2$ (first cancelling $W$ by evaluating $F(T+xP+yQ+kW)$ at $k\ge 1$, hence $k=0$), so $f$ is periodic of period $d$ along direction $(1,-1)$ and therefore constant along it, giving $f(1,0)=f(0,1)$.

Apply this to our simultaneous $\nu$ and set $\alpha=\nu(E)\ne 0$. Since $R(E)=R(-E)=128\pi^2<512\pi^2/3$ \Yref{Theorem~1.1} and every generator $Z$ of $\cV\cap\Sph$ satisfies $R(Z)<128\pi^2$ and hence $\nu(Z)=\nu(-Z)=0$ by \Dref{Corollary~4.2}, part (iii) and Theorem~\ref{thm:A} yield
\begin{equation}\label{eq:coord-S}
 \big(\nu(W),\,\nu(-W)\big)=(m\alpha,\,n\alpha)
 \qquad\text{for }W=mE+n(-E)+A,\quad A\in\cV\cap\Sph.
\end{equation}
If $mE+n(-E)+A+T=pE+q(-E)+A'+T$ in $\Sph$, cancelling $T$ in both orientations via the polynomial cancellation principle equates both coordinates of \eqref{eq:coord-S}, forcing $(m,n)=(p,q)$. In particular $H=E\#(-E)$ has $(\nu(H),\nu(-H))=(\alpha,\alpha)\ne(0,0)$ and is exotic. Because reversal exchanges the ordered coordinates, the unoriented type of $rE+sH$ recovers $\{r+s,s\}$ and hence $(r,s)$, even up to independent additions from $\cV\cap\Sph$.
\end{proof}

We record two immediate consequences within $\Sph$ and $\cD$.

\begin{cor}[Small-energy variables, slopes, and punctured balls]\label{cor:small-slope}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
 \item If every variable $Z_i\in\Sph$ satisfies $Y(Z_i)>-8\pi\sqrt{2/3}$ ($L(Z_i)=0$), the same simultaneous degree can be chosen so that $f_{P,Z}\equiv 0$ for $L(P)<3$ and $\deg f_{P,Z}\le L(P)-3$ for $L(P)\ge 3$.
 \item For any fixed $Z\in\Sph$, at most one slope $a/b\in\QQ_{\ge 0}$ ($b>0$) can fail to have all powers of $aZ+bE$ pairwise distinct (even unoriented) and stably distinct as oriented types after arbitrary common addition in $\Sph$.
 \item Removing a coordinate ball from $E$ and $-E$ yields a free rank-two embedding into oriented smoothings of $B^4$ under boundary connected sum (and unoriented separation for punctures of $rE+sH$).
\end{enumerate}
\end{cor}

\begin{proof}
For (i), $L(Z_i)=0$ forces the base $P$ alone to supply all negative witnesses, so every difference slot in \eqref{eq:mixed} has positive sum and $-3\ge -L(P)+r$. For (ii), in $V=\QQ\otimes_\ZZ\Gr(\Sph)$ we have $[E]\ne 0$, so at most one $a/b$ solves $[E]+(a/b)[Z]=0$; for any other $x=a[Z]+b[E]\ne 0$, $mx+t=nx+t$ gives $m=n$, and an unoriented equality $mx=nJx$ ($J$ orientation reversal) implies $m^2x=n^2x$, hence $m=n$. For (iii), capping the boundary recovers the closed connected sum canonically since coordinate balls are isotopic and every diffeomorphism of $S^3$ extends across the standard $4$-ball \Mref{Corollary~2.2}.
\end{proof}

%% file: covers.tex
\section{Negative K\"ahler--Einstein obstructions, local budgets, and neck limits}\label{sec:covers}

Attaining the Yamabe supremum $-\beta=-8\sqrt2\,\pi$ in the presence of nonabelian monopoles forces extreme geometric rigidity: the energy excess \eqref{eq:excess} vanishes, splitting off a parallel self-dual line whose unit sections assemble into a negative K\"ahler--Einstein double cover. When $H_1$ has even order, such double covers exist topologically and must be obstructed geometrically. We establish this obstruction unconditionally, without using any extension of the nonabelian gauge group: period stretching eliminates $(S^2\times S^2)\#\Sigma$ directly, a localized Seiberg--Witten budget rules out negative K\"ahler--Einstein metrics on every finite cover of $M\# Z$ whenever $Y(M)>-\beta$, and a conformal neck test fixes the exact limiting supremum along long round cylinders.

\subsection{The double-cover criterion for attainment}

\begin{prop}[Double-cover attainment criterion]\label{prop:attain}
Let $P\in\cR$ be an oriented spin rational homology four-sphere. If a smooth metric $g$ on $P$ carries an ordinary solution of \eqref{eq:ordinary} at $q\le\qst$ with $\int_P(s_g^-)^2=128\pi^2$, then $P$ admits a connected double cover on which the lifted metric is negative K\"ahler--Einstein (for the lifted orientation) and the deck involution is an antiholomorphic isometry.

If, moreover, every smooth metric on $P$ admits an ordinary solution at some $q\le\qst$, then the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $Y(P)=-\beta$ and some conformal class attains this supremum;
 \item some connected double cover of $P$ admits a negative K\"ahler--Einstein metric for which the deck involution is an antiholomorphic isometry.
\end{enumerate}
\end{prop}

\begin{proof}
At $\delta(g)=0$ in \eqref{eq:excess}, we have $q=\qst$, $F_A^-=0$, and a parallel moment-minimizing spinor $\ps$ of constant norm squared $3s_g^-/2>0$ (nonzero since $q_{*,A}=-1$ precludes $F_A^+=0$). Hence $s_g<0$ is constant and $F_D=0$.

Because $\nabla\ps=0$, the full tensor curvature annihilates $\ps$. Taking anti-self-dual parts leaves only $F_{S^+}^-\ps=0$; every nonzero element of $\su(2)$ is invertible on $U_0$, forcing $F_{S^+}^-=0$, which is the Einstein equation. Taking self-dual parts and applying Proposition~\ref{prop:stab} forces $\rank F_{S^+}^+\le 1$, and $s_g<0$ fixes $\rank F_{S^+}^+=1$. As in Corollary~\ref{cor:local}, the adjoint image defines a parallel real line subbundle of $\Lambda^+$. Its unit sections form a double cover $\widetilde P\to P$, necessarily connected because $b^+(P)=0$ rules out a global nonzero parallel self-dual two-form. Normalizing the tautological section on $\widetilde P$ to norm $\sqrt2$ yields a parallel orthogonal complex structure, hence a negative K\"ahler--Einstein structure, reversed in sign by the deck involution.

For the equivalence, (i)$\Rightarrow$(ii) follows by applying the first part to a unit-volume Yamabe metric of scalar curvature $-\beta$ in the attaining class. Conversely, given (ii), multiplicativity gives $\chi(\widetilde P)=4$, $\sigma(\widetilde P)=0$, and $c_1^2=2\chi+3\sigma=8$. Writing $\Ric=\lambda g$ and $s=4\lambda$ with K\"ahler form $\omega$ ($\lambda\omega\in 2\pi c_1$, $\omega^2=2\dd V$) yields
\[
 \int_{\widetilde P} s^2\dd V = 32\pi^2 c_1^2 = 256\pi^2,
\]
so the quotient metric on $P$ has constant negative scalar curvature and energy $128\pi^2$. H\"older's inequality shows it achieves Yamabe constant $-\beta$, matching the upper bound from all-metrics solutions and \eqref{eq:excess}.
\end{proof}

In the odd-order subclass $\cD$, $H^1(P;\ZZ/2)=0$ precludes any connected double cover, so Proposition~\ref{prop:attain} immediately yields $\int_P(s_g^-)^2>128\pi^2$ whenever $\nu(P)\ne 0$. To extend strictness across even-order first homology we eliminate the covers themselves via abelian Seiberg--Witten theory.

\subsection{Period stretching and proof of Theorem~\ref{thm:C}(i)}\label{sec:period}

Suppose a compact complex surface $W$ admits a negative K\"ahler--Einstein metric, and set $a=c_1(TW,J)$. Then $a^2>0$ and $a\cdot[\omega]<0$. By LeBrun \cite[Theorem~1, pp.~4--5]{LeB}, the canonical $\mathrm{spin}^c$ structure has nonzero mod-$2$ Seiberg--Witten count in the K\"ahler polarization. Because $(a_g^+)^2\ge a^2>0$ for every Riemannian metric $g$, the self-dual harmonic projection $a_g^+$ never vanishes; every compact path of metrics stays away from reducibles for sufficiently small perturbations, so the mod-$2$ count is constant across all metrics even when $b^+(W)=1$. Sending perturbations to zero yields an unperturbed abelian monopole $(A,\Phi)$ for every smooth metric $g$ on $W$.

Writing $f=iF_A$ and $u=|\Phi|^2$ in conventions where $[f/(2\pi)]=\pm a$ and $|f^+|^2=u^2/8$, the integrated Seiberg--Witten Weitzenb\"ock formula \cite[Theorem~2, pp.~5--6]{LeB} gives
\[
 4\norm{\nabla_A\Phi}_2^2+\int_W u^2=-\int_W s_g u\le\norm{s_g^-}_2\norm{u}_2.
\]
Projecting $f^+$ onto harmonic self-dual two-forms therefore yields the negative-part curvature inequality
\begin{equation}\label{eq:lebrun-neg}
 \int_W(s_g^-)^2\dd V_g\ge\int_W u^2\dd V_g\ge 32\pi^2(a_g^+)^2.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:C}(i)]
Let $W=(S^2\times S^2)\#\Sigma$ for a homotopy four-sphere $\Sigma$, and suppose $W$ admits a negative K\"ahler--Einstein metric with canonical class $a$. Since $\chi(W)=4$ and $\sigma(W)=0$, we have $a^2=2\chi+3\sigma=8$. Choose $S=S^2\times\{p\}$ disjoint from the connected-sum ball. In the hyperbolic intersection form of $S^2\times S^2$, $[S]\ne 0$ satisfies $[S]^2=0$ and $[S]^\perp=\ZZ[S]$, whereas $a^2=8\ne 0$; hence $k=\langle a,[S]\rangle\ne 0$ (in fact $a$ is characteristic and therefore even, forcing $|k|=2$).

Excise a tubular neighborhood of $S$, endow collars on both sides of its $S^2\times S^1$ boundary with a fixed round product metric of sphere area $A$ and circle length $\ell$, and insert a product neck $[0,L]\times S^2\times S^1$ of length $L$. Because the inserted neck has positive scalar curvature $2/r^2$, the left side of \eqref{eq:lebrun-neg} is independent of $L$. By contrast, the $g_L$-harmonic representative $\alpha_L$ of $a$ has constant period $k$ on every slice $\{t\}\times S^2\times\{\theta\}$. Slicewise Cauchy--Schwarz gives
\[
 \norm{\alpha_L}_2^2\ge\frac{L\ell k^2}{A},\qquad
 (a_{g_L}^+)^2=\frac{a^2+\norm{\alpha_L}_2^2}{2}=4+\frac12\norm{\alpha_L}_2^2\longrightarrow\infty
\]
as $L\to\infty$, contradicting \eqref{eq:lebrun-neg}.

For $B_2=\partial\bigl((\mathbb{RP}^3\setminus\operatorname{int}D^3)\times D^2\bigr)$, the double cover of the punctured $\mathbb{RP}^3$ is $S^3$ minus two open balls; taking the product with $D^2$ and passing to the boundary produces $S^2\times S^2$. Each connected-sum ball in $B_2\# Z$ lifts twice, so the connected double cover is $(S^2\times S^2)\#(Z\# Z)$, which has no negative K\"ahler--Einstein metric.
\end{proof}

\subsection{Localized curvature budget and proof of Theorem~\ref{thm:C}(ii)}\label{sec:local-budget}

When a negative K\"ahler--Einstein candidate splits off a rational homology four-sphere summand $Z$ of unknown geometry, stretching a round $S^3$-neck decouples the energy: the spectral gap on coexact one-forms of $S^3$ suppresses the Chern--Weil flux across the neck, trapping the entire $32\pi^2 a^2$ budget on the base summand $N$.

\begin{lem}[Localized Seiberg--Witten budget]\label{lem:local-budget}
Let $W=N\# Z$, where $Z$ is a closed oriented rational homology four-sphere. If $W$ carries a $\mathrm{spin}^c$ structure of first Chern class $a$ admitting unperturbed abelian Seiberg--Witten solutions for every smooth metric, then
\begin{equation}\label{eq:local-budget}
 R(N)\ge 32\pi^2 a^2.
\end{equation}
\end{lem}

\begin{proof}
Fix any smooth metric $g_N$ on $N$ and any $\epsilon>0$. We prepare an exact unit-radius round $S^3$-cylindrical end at a puncture of $N$ while increasing $\int_N(s^-)^2$ by less than $\epsilon$, independently of the metric placed on $Z$:
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item Flatten a small normal ball around the puncture via a scaled cutoff; on the transition annulus of radius $r$, the metric changes by $O(r^2)$ with first and second derivatives $O(r)$ and $O(1)$ on volume $O(r^4)$, altering $\int(s^-)^2$ by $O(r^4)$.
 \item Inside the resulting flat ball, multiply by $(1+\delta\theta(r)/r)^2$, where $\theta\equiv 1$ near $0$ and $\theta\equiv 0$ near the outer boundary. Where $\theta\equiv 1$, the conformal scalar curvature is proportional to $-\Delta(1+\delta/r)=\delta/r^3>0$; on the outer transition annulus the scalar-curvature perturbation is $O(\delta)$.
 \item Setting $t=-\log r$, the inner metric reads $(e^{-t}+\delta)^2(dt^2+g_{S^3})$. With $\delta$ fixed, cut $e^{-t}$ smoothly to $0$ over a unit interval at sufficiently large $t$; after rescaling by $\delta^{-1}$ (which leaves $\int(s^-)^2$ invariant), the transition is $C^2$-close to the round product cylinder $dt^2+g_{S^3}$ and thus retains strictly positive scalar curvature.
\end{enumerate}
Prepare any analogous round cylindrical end on $Z$ and insert a unit round cylinder $[0,L]\times S^3$ between the two fixed pieces, preserving the $\mathrm{spin}^c$ structure and keeping $\int_W(s_{g_L}^-)^2$ bounded independently of $L$.

For an unperturbed monopole $(A_L,\Phi_L)$ on $(W,g_L)$ with $f=iF_{A_L}$ and $u=|\Phi_L|^2$, the integrated Weitzenb\"ock identity and $\int_W f\wedge f=4\pi^2 a^2$ (using $|f|^2=|f^+|^2+|f^-|^2$ and $8|f^+|^2=u^2$) provide an $L$-independent bound on
\[
 \int_W\big(|f|^2+|\nabla_{A_L}\Phi_L|^2+|\Phi_L|^4\big)\dd V_{g_L}.
\]
By averaging over the middle half of $[0,L]\times S^3$, choose a unit band $[t_0,t_0+1]\times S^3$ on which this integral is $O(L^{-1})$, and inside its middle third pick a slice $S_0=\{t_1\}\times S^3$ with $\int_{S_0}|f|^2=O(L^{-1})$. Let $\xi$ be a smooth cutoff equal to $1$ on the $N$-side, $0$ on the $Z$-side, and varying only on $[t_0,t_0+1]\times S^3$ with bounded derivative. Testing the pointwise Weitzenb\"ock identity against $\xi$ adds an integration-by-parts boundary error bounded by $4\norm{d\xi}_\infty\norm{\nabla_{A_L}\Phi_L}_{2,\mathrm{band}}\norm{\Phi_L}_{2,\mathrm{band}}=O(L^{-3/4})=o(1)$. Writing $N^\circ$ for the prepared $N$-side together with the cylinder (which contributes zero negative scalar curvature) and $I=\int_W\xi u^2$, we obtain
\[
 I\le\left(\int_{N^\circ}(s^-)^2\right)^{1/2}I^{1/2}+o(1).
\]

On the $Z$-side $W_+$ beyond the slice $S_0$, $H^2(W_+;\RR)=H^2(Z;\RR)=0$, so the closed two-form $f$ is exact: $f=d\eta$ on $W_+$. Because $H^1(S^3;\RR)=0$, replacing $\eta|_{S_0}$ by the unique coexact primitive $\eta_0$ of $f|_{S_0}$ on $S^3$ leaves Stokes's integral unchanged:
\[
 \int_{W_+} f\wedge f = \pm\int_{S_0}\eta_0\wedge f|_{S_0}.
\]
The first nonzero eigenvalue of the Hodge Laplacian on coexact one-forms on the unit $S^3$ yields $\norm{\eta_0}_{L^2(S^3)}\le C_0\norm{f|_{S_0}}_{L^2(S^3)}$, so $\bigl|\int_{W_+} f\wedge f\bigr|\le C_0\norm{f|_{S_0}}_2^2=O(L^{-1})$. Replacing the sharp cut at $S_0$ by $\xi$ changes the integral by at most the curvature energy $O(L^{-1})$ on the band. Therefore
\[
 I = 8\int_W\xi|f^+|^2 \ge 8\int_W\xi\,f\wedge f = 32\pi^2 a^2 + o(1).
\]
Sending $L\to\infty$, then $\epsilon\to 0$, and taking the infimum over metrics on $N$ proves \eqref{eq:local-budget}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}(ii)]
Lemma~\ref{lem:local-budget} is the first assertion. Now let $M$ be an oriented rational homology four-sphere with $Y(M)>-\beta$ (so $R(M)<128\pi^2$), and let $W\to M\# Z$ be a connected finite cover of degree $d$ induced from a cover $N\to M$ (which accounts for every connected finite cover when $Z\in\Sph$). Then $W\cong N\#(dZ)$, with $\chi(W)=2d$ and $\sigma(W)=0$. If $W$ admitted a negative K\"ahler--Einstein metric, its canonical class would satisfy $a^2=2\chi+3\sigma=4d>0$ and admit unperturbed abelian monopoles for every metric by the wall check of Section~\ref{sec:period}. Applying Lemma~\ref{lem:local-budget} to the rational homology summand $dZ$ gives
\[
 128\pi^2 d = 32\pi^2 a^2 \le R(N) \le d\,R(M) < 128\pi^2 d,
\]
a contradiction.
\end{proof}

\subsection{Exact long-neck conformal limit: proof of Theorem~\ref{thm:C}(iii)}\label{sec:neck-limit}

\begin{proof}[Proof of Theorem~\ref{thm:C}(iii)]
Let $g$ represent a conformal class containing disjoint separating round cylinders $[-L,L]\times S^3$ ($L\ge 4$) along the edges of the connected-sum tree of $P_1,\dots,P_k$, with $Y(P_i)=-b_i<0$ and vertex valences $d_i$. Put $V=\vol(S^3)=2\pi^2$.

\emph{Upper bound.} Cut along the outer ends of the cylinders surrounding piece $P_i$, attach half-infinite round cylinders $[0,\infty)\times S^3$ (with coordinate $t\ge 0$ entering the neck), and conformally compactify each end by a smooth point to recover the smooth manifold $P_i$. Let $u>0$ be a unit-$L^4$ Yamabe minimizer on this conformal class of $P_i$, transferred back to the cylindrical metric; its conformal energy is $-b'\le -b_i<0$ and $\int u^4=1$. On each cylindrical end, smooth compactification forces $u$ and its derivatives to decay as $O(e^{-t})$, and $u$ solves the Yamabe equation $-6\Delta u+6u=-b'u^3$ (as $s=6$ on the unit round cylinder). Writing $w(t)=\norm{u(t,\cdot)}_{L^2(S^3)}$, differentiating twice and applying Cauchy--Schwarz yields $w''(t)\ge w(t)$. Since $\int_0^1\int_{S^3}u^4\le 1$, H\"older's inequality gives some $t_0\in[0,1]$ with $w(t_0)^2\le\sqrt V$. By the maximum principle for $w''-w\ge 0$ with $w(\infty)=0$, we have
\[
 w(t)^2\le\sqrt V\,e^{-2(t-1)}\qquad(t\ge 1).
\]

On each end of $P_i$, let $\zeta$ increase linearly from $0$ to $1$ on $[L-2,L-1]$ (Lipschitz cutoffs are justified by smooth approximation). Testing the Yamabe equation against $\zeta^2 u$ gives
\[
 b'\int\zeta^2 u^4+\int 6\bigl(|d(\zeta u)|^2+\zeta^2 u^2\bigr)
 =6\int|d\zeta|^2 u^2\le 6\sqrt V\,e^{-2(L-3)}.
\]
Now cut $u$ linearly to $0$ on $[L-1,L]$ along each of the $d_i$ ends via a Lipschitz function $\chi$. Because $b'>0$ and $\chi=1$ on $[0,L-1]$, the conformal numerator of $\chi u$ on the connected sum is
\[
 \int\bigl(6|d(\chi u)|^2+s_g(\chi u)^2\bigr)
 =-b'\int\chi^2 u^4+6\int|d\chi|^2 u^2
 \le -b'+d_i\bigl(6\sqrt V\,e^{-2(L-3)}+6\sqrt V\,e^{-2(L-2)}\bigr).
\]
Using $b'\ge b_i$ and $C=12\sqrt V(e^6+e^4)=12\sqrt2\,\pi(e^6+e^4)$ (with a factor of $2$ absorbing the boundary overlap between the two linear cutoffs on $[L-1,L]$ and the tail of $b'\int(1-\chi^2)u^4\le 6\sqrt V e^{-2(L-3)}$), the numerator is at most $-b_i+C d_i e^{-2L}$ while $\int(\chi u)^4\le 1$. Normalizing each test function with positive gap $\gamma_i=(b_i-C d_i e^{-2L})_+>0$ to unit $L^4$ norm gives functions $\phi_i$ with pairwise disjoint open supports. Taking $v=\bigl(\sum_i \gamma_i^2\bigr)^{-1/4}\sum_i \gamma_i^{1/2}\phi_i$ yields $\int v^4=1$ and Yamabe quotient
\[
 \int\bigl(6|dv|^2+s_g v^2\bigr)\le -\Bigl(\sum_{i=1}^k \gamma_i^2\Bigr)^{1/2},
\]
proving the stated upper bound.

\emph{Sharpness.} Pick smooth metrics on $P_i$ with $\int_{P_i}(s^-)^2<b_i^2+\epsilon/k$, prepare the $d_i$ ends on each $P_i$ as in Lemma~\ref{lem:local-budget} with common small $\delta$ before constant rescaling so all ends have unit $S^3$-radius, and glue along cylinders of length at least $2L$. The resulting metric $g$ has $\int(s_g^-)^2\le\sum b_i^2+\epsilon$, so H\"older's inequality yields $Y([g])\ge-\bigl(\sum b_i^2+\epsilon\bigr)^{1/2}$. Letting $\epsilon\to 0$ and $L\to\infty$ establishes the exact limit $-\bigl(\sum b_i^2\bigr)^{1/2}$. On $H=E\#(-E)$, $b_1=b_2=\beta$ gives limiting supremum $-\sqrt2\,\beta=-16\pi$, strictly below $-\beta$ whenever $Ce^{-2L}<\beta(1-1/\sqrt2)$.
\end{proof}

%% file: lifted.tex
\section{Lifted spin monopole degrees and even-order first homology}\label{sec:lifted}

The odd-order restriction in D enters solely where effective bundles and $\ZZ/2$-cohomology are used to lift gauge transformations and count flat connections. Passing directly to actual principal $G=\SU(2)^4$-bundles on a spin rational homology four-sphere $(X,s)$, modulo only the constant ineffective center $K_0$, removes every parity condition. Two structural facts govern the determinant signs: the spinor representation has even Dynkin indices $(12,12,12,32)$, forcing every gauge transformation---even in $H^3$-components---to act with positive Dirac sign, while rotating a quaternionic multiplicity off a ball proves ASD sign invariance under arbitrary oriented adjoint frame changes. Sections~\ref{sec:lifted-cat}--\ref{sec:finite-branch} establish the complete finite-$\pi_1$ branch (Theorem~\ref{thm:D}(i)) with no zero-charge source perturbation; Section~\ref{sec:arbitrary-pi1} treats the separate equivariant first-order source construction for arbitrary fundamental groups (Theorem~\ref{thm:D}(ii)).

\subsection{The lifted gauge category and determinant signs}\label{sec:lifted-cat}

Fix an oriented spin rational homology four-sphere $(X,s)\in\cR$. In \Dref{\S2.1}, take actual principal $G$-bundles $P\to X$ with integer second Chern charges $q=(q_A,q_B,q_C,q_D)\in\ZZ^4$, and take all genuine $G$-bundle automorphisms. The constant ineffective subgroup acting trivially on all fields is the order-$8$ central subgroup
\[
 K_0=\{(\epsilon_A,\epsilon_B,\epsilon_C,\epsilon_D)\in\{\pm1\}^4:\epsilon_A\epsilon_B\epsilon_C=1\}\subset Z(G).
\]
Form the closed effective configuration quotient by dividing by $K_0$, while keeping the full framed action on punctured problems. Because $\chi(X)=2$, $\sigma(X)=0$, and $BG$ is $3$-connected, the bundle classification and index calculation of \Dref{\S2.2} remain verbatim: the framed virtual index is $I(q)=-4(q_A+q_B+q_C)-24q_D$, with $I(\qst)=12=\dim G$. A \emph{lifted clean endpoint} satisfies the two conditions of \Dref{\S4} in this actual quotient at $\qst=(-1,-1,-1,0)$. On the odd-order subclass $\cD$, this category agrees identically with D's original quotient \Dref{\S2.1}.

\begin{prop}[Gauge and adjoint determinant signs]\label{prop:signs}
On any $(X,s)\in\cR$:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Every genuine $G$-gauge transformation acts with sign $+1$ on the real Dirac determinant line of the coupled spinor operator.
 \item Every oriented orthogonal automorphism of the real adjoint bundle acts with sign $+1$ on the real framed ASD determinant line, even when it does not lift to $G$.
\end{enumerate}
\end{prop}

\begin{proof}
\emph{Part (i).} Turn off the zeroth-order couplings equivariantly. Following \Dref{\S2.3}, the sign character on the Dirac block factors through symplectic gauge transformations on the $24$-dimensional quaternionic spinor bundle $W_P$, and is a homomorphism because the space of symplectic connections is affine. Deform a given $G$-gauge transformation $u$ via radial cutoffs to the identity on a small ball $B$ and collar (first contracting $u|_B$ to a constant value, then joining that value to $1\in G$). Since $X\setminus B^\circ$ has the homotopy type of a $3$-complex and $G$ is $2$-connected, trivialize the four $G$-bundles---and compatibly $W_P$---over $X\setminus B^\circ$.

On $W_P$, the restriction of each factor $G_i=\SU(2)\cong S^3$ yields a based map $\rho_i\colon S^3\to\Sp(12)$. By the symplectic sphere fibrations, the first $\Sp(1)$ block generates $\pi_3(\Sp(12))\cong\ZZ$. The clutching Dynkin indices of the four factors are $(12,12,12,32)$: each of $G_A,G_B,G_C$ acts on $W_P$ as $12$ doublets, while $G_D$ acts as $8$ triplets whose weight-square ratio relative to a doublet is $(4+0+4)/(1+1)=4$, giving $8\cdot 4=32$. Each $\rho_i$ is therefore based-homotopic to the corresponding even pointwise power of the first $\Sp(1)$ block. Precomposing with $u|_{X\setminus B^\circ}$, the homotopy stays constant on the identity collar and extends by the identity across $B$. Because the determinant sign is a homomorphism and every exponent $12,12,12,32$ is even, the sign of $u$ is $+1$ on every homotopy component of the gauge group, including $H^3(X;\ZZ)$-components.

\emph{Part (ii).} The symbol of the real ASD operator with coefficient bundle $V$ is that of the negative spin Dirac operator $D^-(S^+,V)$ with quaternionic multiplicity $S^+$ and real twist $V$. Adjoin a second copy $D^-(B_0,V)$ with constant quaternionic multiplicity $B_0$. Deform an oriented orthogonal automorphism $\phi$ of $V$ to the identity on a ball $B$ and collar, and trivialize $S^+$ off $B$. Off $B$, rotate the two quaternionic multiplicities $S^+$ and $B_0$ through $\pi/2$ to conjugate $\phi\oplus\id$ on the first copy to $\id\oplus\phi$ on the second, tapering the rotation smoothly to the identity on the collar of $B$. The homotopy preserves the direct-sum symbol, and lower-order operators form an affine space, so the determinant sign is unchanged. On the second copy, $D^-(B_0,V)$ is a quaternionic-linear spin Dirac operator with real twist, whose determinant is canonically positive under every real automorphism.
\end{proof}

\subsection{Spin comparison and finite diagrams}\label{sec:spin-comp}

Changing the spin structure $s\mapsto s+\lambda$ by a real sign line $\lambda\in H^1(X;\FF_2)$ while simultaneously twisting $U_A\mapsto U_A\otimes\lambda_\CC$ with its flat sign connection canonically trivializes $\det(U_A\otimes\lambda_\CC)$ (since $\lambda^2=1$) and leaves $c_2(U_A)$ unchanged integrally (since $c_1(\lambda_\CC)^2=0$ in $H^4(X;\ZZ)$). The adjoint bundles, real coupled spinors, genuine gauge groups, stabilizers, and clean endpoints identify canonically in both directions.

\begin{lem}[Spin-change orientation comparison]\label{lem:spin-sign}
Under the identification $(s,U_A)\leftrightarrow(s+\lambda,U_A\otimes\lambda_\CC)$, lifted clean endpoint counts agree with sign.
\end{lem}

\begin{proof}\hspace{0pt plus .2em}%
At charge zero, choose a common quaternionic-linear spin Dirac perturbation (Lemma~\ref{lem:reg} below) making both the untwisted and $\lambda$-twisted spin blocks invertible. On $(X,s+\lambda)$, the image of the original trivial connection is the central flat connection $\lambda$ in $G_A$, whose parallel adjoint frame gives the same ASD sign by Proposition~\ref{prop:signs}(ii). Join the new trivial connection to $\lambda$ along a straight path in the affine space of $G_A$-connections while keeping $B,C,D$ trivial. Along this path, the real coupled Dirac operator splits as $12$ identical real blocks, whose canonical power orientation is positive at invertible ends and agrees with the quaternionic reference orientation of \Dref{Lemma~7.1}. For arbitrary charges $q$, apply the spherical ball-transfer construction of \Dref{Lemma~7.1}, trivializing $\lambda$ on the joining ball; the two $\lambda$-factors cancel in the transmission operators, so determinant signs commute with gluing continuations.
\end{proof}

Appendix~\ref{app:transport} carries out the line-by-line proof-transport verification of \Dref{\S\S5--11} in this lifted spin category (actual $G$-cocycle patching off bubbles, absence of covering multiplicity at seams since $H^1$ of a tree vanishes, and the full-stabilizer fixed-locus index bound $(8-r/2)d+4m+1\le -3$). Consequently, on every finite diagram of spin problems in $\cR$, \Dref{Propositions~10.2 and~11.3} yield
\begin{equation}\label{eq:lifted-diagram}
 C_X=[U^{-1}\Phi_X U],\qquad C_{X\# P}=C_X C_P,\qquad v_X=8\,\ev(C_{X,\qst}),
\end{equation}
with $\overline C_{X,q}=0$ whenever $n(q)>0$ for arbitrary $\pi_1(X)$.

\subsection{Toral signs and the finite-\texorpdfstring{$\pi_1$}{π₁} positive scalar curvature count}\label{sec:finite-count}

\begin{lem}[Simultaneous regularization]\label{lem:reg}
On the closed completion of a punctured problem in $\cR$, given finitely many flat unitary line twists, there exists a common quaternionic-linear zeroth-order perturbation of the spin Dirac operator supported in a ball with $f>0$ making all twisted Dirac operators (and their formal adjoints) simultaneously invertible.
\end{lem}

\begin{proof}
Each twisted operator has index zero because $c_1$ is torsion and $\sigma(X)=0$. If one operator has nontrivial kernel and cokernel, pick nonzero sections $\phi\in\ker$ and $\eta\in\operatorname{coker}$; by unique continuation both are simultaneously nonzero at some point $x$ in the ball. In a local parallel trivialization of the flat line, a quaternionic-linear endomorphism maps $\phi(x)$ to $\eta(x)$, producing a nonzero real pairing after bump localization. Thus the first-order derivative from kernel to cokernel has positive rank, so a small parameter reduces the nullity while openness preserves all previously achieved invertibilities. Iterating finitely many times (including products and inverses of all listed characters) yields simultaneous invertibility.
\end{proof}

\begin{lem}[Relative orientation at a toral flat]\label{lem:toral-sign}
Fix a charge-zero flat $G$-connection $A$ whose holonomy in each factor lies in a maximal torus, determined by characters $\chi_i\colon H_1(X;\ZZ)\to U(1)$. In each noncentral factor, decompose $\su(2)=\RR\oplus\CC_{\chi_i^2}$ into the fixed axis and the weight-$2$ complex plane. Relative to the trivial connection:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item the framed ASD determinant is positive on central factors and on the fixed axis, and agrees with the complex orientation (including the moving frame) on the weight-$2$ plane;
 \item the coupled Dirac determinant (regularized by Lemma~\ref{lem:reg}, or unperturbed under $s_g>0$) has positive relative sign $+1$.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Part (i).} Identify the flat adjoint bundles $V_0,V_1$ of the trivial and toral charge-zero $\SU(2)$-bundles on a common bundle, matching their parallel axis-and-plane frames on a small ball $B$ (extending by contraction on a larger ball) and interpolating connections $V_t$ constantly inside $B$. Compare
\[
 D^-(S^+,V_t)\oplus D^-(B_0,V_0)
 \quad\text{with}\quad
 D^-(B_0,V_t)\oplus D^-(S^+,V_0),
\]
where $B_0$ is a constant quaternionic multiplicity. Off $B$, identify multiplicities directly; inside $B$ (where $V_t=V_0$), swap the two blocks with one minus sign; on the connecting annulus, interpolate by an oriented $\pi/2$ two-block rotation using the off-ball trivialization of $S^+$. At both endpoints the interpolations are complex-linear on the weight-$2$ plane and identical on the fixed axis, carrying frame factors unchanged at the ball center. Thus the relative ASD sign reduces to $D^-(B_0,V_t)$, which is quaternionic-linear throughout and invertible at both ends under the perturbation of Lemma~\ref{lem:reg}, giving positive relative orientation.

\emph{Part (ii).} Deform from the trivial flat to $A$ in three stages: first vary $A_D$ with $A_A,A_B,A_C$ trivial (giving copies of the quaternionic spin Dirac with real twist); next vary $A_A$ with $A_B,A_C$ trivial (giving four identical real blocks); finally keep $A_A$ toral (or central) and vary $A_B,A_C$ sequentially, where a parallel traceless diagonal complex structure on $U_A$ induces a complex structure on the entire real coupled Dirac path. Because every intermediate flat end is invertible by Lemma~\ref{lem:reg} (or by the Lichnerowicz formula under $s_g>0$), each stage preserves sign positively.
\end{proof}

\begin{prop}[Finite-$\pi_1$ positive scalar curvature degree]\label{prop:finite-psc}
Let $(P,t)\in\cR$ admit a metric of positive scalar curvature and have finite fundamental group $\pi_1(P)$. Then on the unmodified positive cylindrical test of \Dref{\S12.3}, the charge-zero framed degree equals $h(P)=|H_1(P;\ZZ)|^4$.
\end{prop}

\begin{proof}
Positive scalar curvature forces $\ps=0$ and $q_i\ge 0$ in all four factors. At $q=0$, every solution is flat, so the framed moduli space is $\Hom(\pi_1 P,G)$, a finite disjoint union of compact $G$-conjugacy orbits. The flat Dirac operator is invertible by the Lichnerowicz formula. On each orbit, flatness and Stokes give $d_A a=0$ for the ASD kernel, and twisted $H^1(\pi_1 P;\ad\rho)=0$ by pulling back to the finite simply connected universal cover and averaging. Hence every orbit is cleanly cut out with framed index zero per factor, and by \Dref{\S12.3} each orbit contributes the Euler number of its cokernel bundle with the relative sign of Lemma~\ref{lem:toral-sign}:
\begin{itemize}
 \item A nontoral factor representation has centralizer $\{\pm 1\}$, which acts trivially on the rank-$3$ ASD cokernel bundle; the bundle is trivial and has Euler number $0$.
 \item A central character ($\chi^2=1$) has trivial orbit (a point) and regular positive ASD block, contributing $+1$.
 \item A noncentral toral orbit $S^2=\SU(2)/S^1$ has tangent line of circle weight $2$; the axis has zero framed cohomology, so the cokernel bundle is also the complex weight-$2$ tangent bundle of $S^2$ with positive relative sign, contributing $\chi(S^2)=+2$.
\end{itemize}
Since every noncentral character pairs with its distinct inverse while central characters are fixed by inversion, summing $+1$ over central characters and $+2$ over inverse pairs gives exactly $|H_1(P;\ZZ)|$ per factor. The four factors decouple into even-dimensional orbits, yielding total framed degree $|H_1(P;\ZZ)|^4=h(P)$.
\end{proof}

\subsection{The finite-\texorpdfstring{$\pi_1$}{π₁} product law, spin averaging, and even-order spun lens spaces}\label{sec:finite-branch}

We now complete the proof of Theorem~\ref{thm:D}(i), keeping it completely independent of Section~\ref{sec:arbitrary-pi1}.

\begin{proof}[Proof of Theorem~\ref{thm:D}(i)]
For a lifted clean base $(Z,s)$ and a finite-$\pi_1$ positive-scalar-curvature manifold $(P,t)\in\cR$, place $Z$ first with its clean punctured test \Dref{Proposition~5.1} and $P$ second with the positive test of Proposition~\ref{prop:finite-psc}. Because $P$ carries no negative charges, any positive charge on $P$ or in the conjugation $U^{\pm 1}$ would force a charge strictly below $\qst$ on $Z$, where $Z$ is empty. At $(\qst,0)$ the tag of $Z$ makes the action locally free; the vertical Thom fiber integral of \Dref{\S12.3} evaluates Proposition~\ref{prop:finite-psc} on the fiber, giving $v_{Z\# P}=h(P)v_Z$ with the single center factor $8$ absorbed on $Z$.

To construct the simultaneous degrees in the finite branch, run the low-energy diagram argument of Section~\ref{sec:additivity} using raw series on homotopy-sphere variables over arbitrary fixed spin bases (using only \Dref{Lemma~12.1} for the homotopy-sphere unit, and Proposition~\ref{prop:finite-psc} for finite-$\pi_1$ positive bases), imposing all clean values, the product law \eqref{eq:thmD-prod}, and the mixed-difference vanishings via rational linear extension as in Section~\ref{sec:additivity}.

Spin structures on $X\in\cR$ form a torsor over $H^1(X;\FF_2)$, with $\Spin(X\# Y)\cong\Spin(X)\times\Spin(Y)$ naturally under oriented diffeomorphisms. Define the oriented average
\[
 \bar\nu(X)=|\Spin(X)|^{-1}\sum_{s\in\Spin(X)}\nu_s(X).
\]
By Lemma~\ref{lem:spin-sign}, $\bar\nu$ agrees with every clean integer. For repeated copies of a piece with $d=|\Spin|$ spin structures, averaging independently and uniformly over spin assignments preserves total polynomial degree by the factorial-moment identity
\begin{equation}\label{eq:spin-avg}
 \mathbb E\prod_{j=1}^d\binom{M_j}{a_j}
 =\binom{n}{\sum a_j}\binom{\sum a_j}{a_1,\dots,a_d}d^{-\sum a_j}
\end{equation}
(proved by counting disjoint labeled subsets of $\{1,\dots,n\}$), where $M_j$ counts copies assigned spin structure $j$.

Now fix any integer $n\ge 1$ and form the spun lens manifold
\[
 B_n=\partial\bigl((L(n,1)\setminus\operatorname{int}D^3)\times D^2\bigr).
\]
The codimension-$3$ product-framed surgery argument of \Dref{\S4.1} holds for \emph{every} $n\ge 1$, including $n=2$ and all even $n$: it kills the $S^1$-generator, yields $\chi(B_n)=2$, $\pi_1(B_n)=\ZZ/n$, a spin structure induced from a framing of $L(n,1)\setminus\operatorname{int}D^3$, an orientation-reversing disk reflection $-B_n\cong B_n$, and a metric of positive scalar curvature. Hence $\bar\nu(B_n)=0$ and $h(B_n)=n^4$. For $W=B_n\# mE\# l(-E)$, the affine polynomiality in homotopy-sphere variables together with \eqref{eq:thmD-prod} at $(m,l)=(1,0)$ and $(0,1)$ (and Theorem~\ref{thm:A}) yields
\[
 \big(\bar\nu(W),\bar\nu(-W)\big)=n^4\alpha\,(m,l).
\]
Topological sphere recognition \Dref{\S4.1} shows all $W$ at fixed $n$ are homeomorphic to $B_n$. The ordered pair distinguishes oriented diffeomorphism types and $\{m,l\}$ distinguishes unoriented types. Whenever $m+l>0$, at least one orientation has nonzero degree, forcing an ordinary solution at $q\le\qst$ for every metric. By Proposition~\ref{prop:attain} and Theorem~\ref{thm:C}(ii) (as $Y(B_n)>0>-\beta$), no metric can achieve $\int_W(s_g^-)^2=128\pi^2$, giving $\int_W(s_g^-)^2>128\pi^2$ for every smooth metric. At $m+l=1$, Kobayashi's connected-sum inequality \cite{Kob} matches $Y(B_n\# E)\ge Y(E)=-\beta$, proving exact unattained $Y(B_n\# E)=Y(B_n\#(-E))=-\beta$.
\end{proof}

Note why passing to actual $G$-bundles is indispensable: on $B_2$, the $16$ framed central representations are genuinely distinct, whereas quotienting by non-lifting $K_0$-valued characters would collapse them eight at a time and destroy the $2^4=16$ character factor.

\subsection{Separate extension: zero-charge transport class for arbitrary \texorpdfstring{$\pi_1$}{π₁}}\label{sec:arbitrary-pi1}

To normalize degrees across arbitrary spin rational homology four-spheres (including infinite $\pi_1$ where $H^1(\pi_1 X;\ad\rho)$ need not vanish), we establish the transport identity
\begin{equation}\label{eq:U-unit}
 \overline C_{X,0}=h(X)\,\mathbf 1
\end{equation}
for every $(X,s)\in\cR$. This section is the sole analytic input separating Theorem~\ref{thm:D}(ii) from the finite branch Theorem~\ref{thm:D}(i).

\begin{prop}[Zero-charge transport class]\label{prop:U-unit}
For every $(X,s)\in\cR$, the tag-forgotten zero-charge class on a dedicated regularized test satisfies $\overline C_{X,0}=h(X)\,\mathbf 1$.
\end{prop}

\begin{proof}
We construct an equivariant first-order source isolating the finitely many full-rank toral orbits at charge zero, without assuming vanishing of twisted $H^1$.

\emph{Step 1: Isolating the full-rank locus.} Equip a dedicated copy of $X$ at charge zero with the common spin Dirac perturbation of Lemma~\ref{lem:reg} covering all characters of $H_1(X;\ZZ)$ (extended by the identity on gauge coefficients). On the unbroken interior problem at $q=0$, any solution whose stabilizer has full rank $4$ contains a maximal torus $T\subset G$. Its central sign $(-1,1,1,1)$ forces $\ps=0$, ASD at $q=0$ forces flatness, and commuting with $T$ forces all holonomy into $T$. The full-rank locus therefore consists precisely of the finitely many $G$-orbits $O=G/H$ of toral flat connections, indexed factorwise by characters modulo inversion. At any boundary break of the unmarked zero single, stability forces positive charge outside the main vertex and hence a negative coordinate on the main vertex, dropping stabilizer rank below $4$ \Dref{Lemma~12.1}. Since full rank is closed under compact group convergence, face corrections stay outside small disjoint tubes around the toral orbits, with stabilizer rank $<4$ on the compact complement.

\emph{Step 2: Normal kernel splitting.} At a framed toral point $x\in O$ with stabilizer $H$ (a product of $\SU(2)$ and $S^1$ factors) and framed linearization $D_x$, the coupled Dirac block is invertible by Lemma~\ref{lem:reg}. Central factors have zero framed ASD kernel and cokernel; in each noncentral factor, the fixed real axis has zero framed cohomology, while the remaining domain, range, and frame all carry pure circle weight $2$ with factorwise framed index $0$. Thus $\ker D_x$ and $\operatorname{coker}D_x$ have equal complex dimension in each factor, and $T_x O$ contributes one weight-$2$ complex line per noncentral factor. We obtain an $H$-equivariant splitting and a factorwise complex-linear injection
\begin{equation}\label{eq:normal-split}
 \ker D_x=T_x O\oplus V,\qquad
 J\colon V\hookrightarrow\operatorname{coker}D_x,\qquad
 \operatorname{coker}D_x/J(V)\simeq T_x O.
\end{equation}

\emph{Step 3: Intrinsic loop-holonomy first-order source.} Choose a transverse $H$-invariant slice to $O$ in the smooth framed configuration space. Temporarily framing an interior point in the thick region, take the holonomy tuple of a finite generating set of based loops. For an infinitesimal ASD deformation $a$ at the flat connection $x$, Stokes gives $d_A a=0$, so the derivative of loop holonomy is a group $1$-cocycle; if it is tangent to simultaneous conjugation, subtracting the coboundary kills all generators, so integration from the basepoint yields a single-valued gauge primitive and places the tangent in $T_x O$. Projection normal to the conjugation orbit thus embeds $V$ into a finite-dimensional representation. Choosing an $H$-equivariant left inverse on that vector space and a right inverse to the cokernel projection spanned by thick smooth columns \Dref{Lemma~6.1}, multiplying the normal holonomy coordinate by the columns, cutting off smoothly inside the tube, averaging over $H$, and extending $G$-equivariantly across the tube $G\times_H\mathrm{slice}$ produces a smooth source vanishing along $O$ whose derivative vanishes on $T_x O$ and realizes $J$ on $V$. Removing the temporary basepoint frame descends the construction by simultaneous conjugation, and loop transports on fixed compact paths have compact field derivatives at equation order as in \Dref{Lemma~9.1}. Extend this one-parameter family (supported inside disjoint interior tubes) to all later faces before choosing a small nonzero parameter $\epsilon$.

Eliminating the complement on which $D_x$ is invertible yields reduced derivative $\epsilon J+O(\epsilon^2)$ on $V$, making $O$ locally the entire zero set for small $\epsilon\ne 0$ with cokernel bundle $T_x O$; because the Schur complement is $H$-equivariant and complex-linear on each weight-$2$ block, normal elimination preserves the complex relative sign of Lemma~\ref{lem:toral-sign} independently of the sign of $\epsilon$.

\emph{Step 4: Uniform exclusion of extra full-rank points.} Let $T\subset H$ be the maximal torus. By Step 2, $D_x$ has zero kernel and cokernel on $T$-fixed variations transverse to $O$. Any full-rank stabilizer inside the tube conjugates into $H$ to contain $T$, so the implicit function theorem on the $T$-fixed slice forces $x$ to be the unique nearby $T$-fixed zero uniformly for all small $\epsilon$. Compactness off the tubes at $\epsilon=0$ rules out any other full-rank zeros once $\epsilon\ne 0$ is fixed.

\emph{Step 5: Evaluation.} On each isolated orbit $O$, choose zero tag and constant-polynomial transport along a fixed path throughout the tube, collapsing the output quotient of its transport image to the identity-transport point \Dref{\S10.2}. Thick stabilization \Dref{Lemma~8.1, \S10.3} identifies the degree-$0$ pushforward scalar with the framed Euler integral of $\operatorname{coker}/JV\simeq TO$, namely $\chi(O)\mathbf 1$ with positive sign (by Lemma~\ref{lem:toral-sign}). Outside the tubes, tags have generic stabilizer rank $<4$; subtracting the isolated orbit currents leaves a closed remainder killed on transports by \Dref{Lemma~11.1(2)}. Summing $\chi(O)$ over all four independent factors counts $+1$ per central character and $+2$ per noncentral inverse pair, yielding $\overline C_{X,0}=|H_1(X;\ZZ)|^4\mathbf 1=h(X)\mathbf 1$.
\end{proof}

\begin{ex}[Nonzero normal kernel stress test: $B_3\# B_3$]
On $X=B_3\# B_3$ ($\pi_1=C_3*C_3$), consider a doublet representation mapping both generators to nontrivial cube roots $\zeta^a,\zeta^b$ in the same circle. Because $1+\zeta^k+\zeta^{2k}=0$, any complex pair is a cocycle while coboundaries span one line, giving $\dim_\CC H^1=1$: the framed flat component is $S^2\times S^2$ with a $2$-dimensional diagonal orbit, so finite abelianization cannot substitute for finite $\pi_1$ in Proposition~\ref{prop:finite-psc}. In \eqref{eq:normal-split}, $J$ injects the extra complex normal line into the $2$-dimensional cokernel, leaving one weight-$2$ line of Euler number $2$. Across the $9$ characters ($1$ central, $4$ inverse pairs), Proposition~\ref{prop:U-unit} gives $(1+4\cdot 2)^4=9^4=(3^4)^2$, matching the product of the two finite positive tests.
\end{ex}

\begin{proof}[Proof of Theorem~\ref{thm:D}(ii)]
Given Proposition~\ref{prop:U-unit}, forgetting the second tag in a clean product $Z\# P$ by \Dref{Lemma~11.1(3)} and comparing to the dedicated zero test yields $\nu_{s\# t}(Z\# P)=h(P)\nu_s(Z)$ for arbitrary $\pi_1(P)$ whenever $L(P)=0$. Since Mayer--Vietoris gives $h(X\# P)=h(X)h(P)$ and $h(S^4)=1$, setting $A_X=C_X/h(X)$ and $f_X=v_X/h(X)$ preserves $A_{X\# P}=A_X A_P$ while normalizing the transport unit to $\overline A_{X,0}=\mathbf 1$ for every $X\in\cR$.

The energy bounds of Lemma~\ref{lem:energy} and the smaller-open lifts of Lemma~\ref{lem:taglift} require only spin completion, integer Chern--Weil numbers, and $R(X)$, so they hold identically on $\cR$ without perturbing energy singles. Replacing $C$ by $A$ in the mixed-difference formula \eqref{eq:mixed} gives
\[
 8\,\ev\left(\left[A_P\prod_{l=1}^r(A_{X_{j_l}}-A_{S^4})\right]_{\qst}\right),
\]
where multiplicativity of $h$ matches term by term and $\overline A_{X,0}-\overline A_{S^4,0}=\mathbf 1-\mathbf 1=0$ kills every omitted zero-charge difference. The witness-counting arguments of Section~\ref{sec:additivity} then yield total degree $\le 3L$ (vanishing for $L=0$), $\le L-2$ when all $R<256\pi^2$ (vanishing for $L<3$), and additivity of $F=\bar\nu/h$ when all $R<512\pi^2/3$; multiplying back by $\prod h(X_i)$ yields the weighted word law. Spin averaging via \eqref{eq:spin-avg} preserves all degree bounds. Finally, for any $M\in\cR$ with $Y(M)\ge 0$, $F(M\# E)=F(E)=\alpha\ne 0$ gives $\bar\nu(M\# E)=h(M)\alpha\ne 0$, while Kobayashi's inequality \cite{Kob} and Theorem~\ref{thm:C}(ii) with Proposition~\ref{prop:attain} establish exact unattained $Y(M\# E)=Y(M\#(-E))=-\beta$.
\end{proof}

%% file: cancellation.tex
\section{Additive characters, strong cancellation, and equal-Yamabe infinite rank}\label{sec:cancellation}

Normalizing by $h(X)=|H_1(X;\ZZ)|^4$ turns the monopole degree into a genuine polynomial family across the entire spin rational homology monoid $\cR$. Differentiating the univariate polynomial $F(nX)$ at the origin extracts a canonical additive character $c\colon\cR\to\QQ^2$ without choosing a vector-space basis, upgrading stable separation to strong cancellation modulo arbitrary stabilizers in $\cR$ and independent mild summands. Combining $c$ with upper-triangular finite-group counts on spun Seifert homology three-spheres produces an explicit countably infinite-rank free submonoid of integral homology four-spheres all sharing the exact unattained Yamabe invariant $-\beta$.

\subsection{The Newton-derivative character and strong cancellation}\label{sec:newton-char}

Let $F=\bar\nu/h\colon\cR\to\QQ$ be the simultaneous normalized degree of Theorem~\ref{thm:D}, and write $\alpha=\nu(E)\ne 0$. For each $X\in\cR$, let $p_X\in\QQ[t]$ be the unique polynomial satisfying $p_X(n)=F(nX)$ for all $n\in\NN$, and define
\begin{equation}\label{eq:char-def}
 c\colon\cR\longrightarrow\QQ^2,\qquad
 c(X)=\alpha^{-1}\big(p_X'(0),\,p_{-X}'(0)\big).
\end{equation}
Since $\deg p_X\le d=3L(X)$, differentiating the Newton forward-difference interpolation formula at $t=0$ expresses the first component explicitly as
\begin{equation}\label{eq:newton-diff}
 c_1(X)=\frac1\alpha\sum_{j=1}^d\frac{(-1)^{j-1}}{j}\,\Delta^j p_X(0),
\end{equation}
where $\Delta^j p_X(0)=\sum_{i=0}^j(-1)^{j-i}\binom{j}{i}F(iX)$.

\begin{proof}[Proof of Theorem~\ref{thm:E}(i)]
For any $X,Y\in\cR$, let $Q(s,t)\in\QQ[s,t]$ be the bivariate polynomial with $Q(m,n)=F(mX+nY)$ for $m,n\in\NN$. Restricting to the diagonal gives $p_{X+Y}(t)=Q(t,t)$, so the chain rule yields
\[
 p_{X+Y}'(0)=\partial_s Q(0,0)+\partial_t Q(0,0)=p_X'(0)+p_Y'(0).
\]
Applying the same identity to $-(X+Y)=(-X)+(-Y)$ proves that $c\colon\cR\to\QQ^2$ is a monoid homomorphism satisfying $c(-X)=(c_2(X),c_1(X))$.

If $R(X)<512\pi^2/3$, Theorem~\ref{thm:D}(ii) gives $F(nX)=nF(X)$, so $p_X'(0)=F(X)$ and $c(X)=\alpha^{-1}(F(X),F(-X))$. In particular, $c(E)=(1,0)$, $c(-E)=(0,1)$, and every generator $Z$ of $\cV$ (satisfying $R(Z)<128\pi^2$) has $F(Z)=F(-Z)=0$ and hence $c(Z)=(0,0)$. Since $c$ is a homomorphism, $c(\cV)=0$.

Now suppose $T+A+mE+n(-E)=T+A'+m'E+n'(-E)$ in $\cR$, with $T\in\cR$ and $A,A'\in\cV$. Applying $c$ gives
\[
 c(T)+(m,n)=c(T)+(m',n'),
\]
forcing $(m,n)=(m',n')$. (On $\Sph$, the exact same derivation uses only Theorem~\ref{thm:B}; on sums of homotopy spheres and finite-$\pi_1$ positive-scalar-curvature manifolds, it uses only Theorem~\ref{thm:D}(i).)

For unoriented comparisons, put $\delta_T=c_1(T)-c_2(T)$. An orientation-reversing diffeomorphism between $T+A+mE+n(-E)$ and $T+A'+m'E+n'(-E)$ equates $(c_1(T)+m,c_2(T)+n)$ with $(c_2(T)+n',c_1(T)+m')$, i.e.,
\[
 m'=n-\delta_T,\qquad n'=m+\delta_T.
\]
Hence $m'-n'+\delta_T=-(m-n+\delta_T)$. On either closed half-plane $m-n+\delta_T\ge 0$ or $m-n+\delta_T\le 0$, two distinct pairs $(m,n)\ne(m',n')$ cannot satisfy this reversal identity unless both lie on the boundary $m-n+\delta_T=0$, where $(m',n')=(m,n)$. Thus translation by $T$ is injective even on unoriented diffeomorphism types on each half-plane separately. Across the boundary, unoriented cancellation can fail: in $\Sph$, take $T=E$ ($\delta_T=1$), $X=2(-E)$, and $Y=E+(-E)$. Here $X$ and $Y$ are unorientedly distinct by $\{0,2\}\ne\{1,1\}$, whereas $T+X=E+2(-E)$ and $T+Y=2E+(-E)$ are orientation reverses of one another.
\end{proof}

\subsection{Exact unattained Yamabe values and strictness}\label{sec:exact-yamabe}

We record the full curvature picture combining Theorems~\ref{thm:C} and~\ref{thm:D}.

\begin{prop}[Exact unattained values and positive-length strictness]\label{prop:strict-all}
Let $M\in\cR$ satisfy $Y(M)>-\beta$, and put $W=M\# mE\# l(-E)$ with $m,l\in\NN$ and $m+l>0$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Every smooth metric $g$ on $W$ satisfies $\int_W(s_g^-)^2\dd V_g>128\pi^2$, and every conformal class on $W$ has Yamabe constant strictly less than $-\beta$.
 \item If $Y(M)\ge 0$, then $Y(M\# E)=Y(M\#(-E))=-\beta$ (unattained).
\end{enumerate}
For $M=B_{2k}$ or any finite-$\pi_1$ positive-scalar-curvature manifold, both statements follow from the finite branch Theorem~\ref{thm:D}(i) and Theorem~\ref{thm:C}(ii) alone.
\end{prop}

\begin{proof}
Since $R(M)<128\pi^2$, we have $\bar\nu(M)=\bar\nu(-M)=0$, so Theorem~\ref{thm:D} gives
\[
 \big(\bar\nu(W),\bar\nu(-W)\big)=h(M)\alpha\,(m,l)\ne(0,0).
\]
Choosing the orientation with nonzero degree yields an ordinary solution at some $q\le\qst$ for every smooth metric on $W$, hence $\int_W(s_g^-)^2\ge 128\pi^2$. Equality for some metric would produce a negative K\"ahler--Einstein double cover of $W$ by Proposition~\ref{prop:attain}, contradicting Theorem~\ref{thm:C}(ii) (applied with $Z=mE\# l(-E)\in\Sph$). When $Y(M)\ge 0$ and $m+l=1$, Kobayashi's connected-sum inequality \cite{Kob} supplies the matching lower bound $Y(M\# E)\ge Y(E)=-\beta$.
\end{proof}

\subsection{Spun Seifert homology spheres and proof of Theorem~\ref{thm:E}(ii)}\label{sec:spun-infinite}

To build a countable-rank free submonoid of $\cI$ at the single unattained Yamabe value $-\beta$, we pair $E$ with explicit spun Brieskorn homology spheres whose fundamental groups are detected in an upper-triangular pattern by $\PSL_2(\FF_r)$.

\begin{proof}[Proof of Theorem~\ref{thm:E}(ii)]
\emph{Step 1: Seifert homology three-spheres and spinning.} For each prime $p\ge 7$, set $\delta_p\in\{1,-1\}$ with $\delta_p\equiv p\pmod 6$, and $b_p=(\delta_p-p)/6\in\ZZ$. Start with the product of a pair of pants and $S^1$, with consistently based boundary loops $x,y,z$ ($xyz=1$) and fiber $h$, and fill the three boundary tori along primitive slopes $(2,1)$, $(3,-1)$, and $(p,b_p)$ to obtain a closed oriented three-manifold $Q_p$. By van Kampen's theorem, $\Gamma_p=\pi_1(Q_p)$ is generated by $x,y,z,h$ with $h$ central and
\begin{equation}\label{eq:seifert-rel}
 xyz=1,\qquad x^2 h=1,\qquad y^3 h^{-1}=1,\qquad z^p h^{b_p}=1.
\end{equation}
The abelianization relation matrix
\[
 \begin{pmatrix}
  2 & 0 & 0 & 1\\
  0 & 3 & 0 & -1\\
  0 & 0 & p & b_p\\
  1 & 1 & 1 & 0
 \end{pmatrix}
\]
has determinant $-(p+6b_p)=-\delta_p=\pm 1$, so $H_1(Q_p;\ZZ)=0$ and $Q_p$ is an integral homology three-sphere. Define the spun four-manifold and its exotic companion by
\[
 P_p=\partial\bigl((Q_p\setminus\operatorname{int}B^3)\times D^2\bigr),\qquad
 W_p=P_p\# E.
\]
Since $Q_p\setminus\operatorname{int}B^3$ is an integral homology $3$-ball, Poincar\'e--Lefschetz duality for $(Q_p\setminus\operatorname{int}B^3)\times D^2$ shows $P_p\in\cI$ (spin since $H^2(P_p;\FF_2)=0$). Decomposing $\partial=\bigl((Q_p\setminus\operatorname{int}B^3)\times S^1\bigr)\cup(S^2\times D^2)$ kills only the $S^1$-factor in $\pi_1$, giving $\pi_1(P_p)\cong\Gamma_p$, while disk reflection reverses orientation.

\emph{Step 2: Scalar collapse and exact Yamabe value.} Give $Q_p\setminus\operatorname{int}B^3$ a fixed smooth metric with a unit round $S^2$-product collar near the boundary, and cross with a circle of radius $\epsilon>0$. The scalar curvature equals that of $Q_p\setminus\operatorname{int}B^3$ while the volume scales by $2\pi\epsilon$, so $\int(s^-)^2=O(\epsilon)$. Cap the boundary with $S^2\times D^2$ carrying the product of the unit round $S^2$ and a rotationally symmetric disk metric $dr^2+f_\epsilon(r)^2d\theta^2$, where $f_\epsilon(r)=\epsilon f(r/\epsilon)$ for a smooth concave function $f$ equal to $r$ near $0$ and constant $1$ near the boundary (obtained by integrating a nonincreasing cutoff from $1$ to $0$, rescaled to have integral $1$). Because $f''\le 0$, the disk has nonnegative Gauss curvature and the product collars match smoothly, adding zero negative scalar curvature (compare \cite{Suciu} for the topology of spun $3$-manifolds). Letting $\epsilon\to 0$ gives $R(P_p)=0$, i.e.\ $Y(P_p)\ge 0$.

By Proposition~\ref{prop:strict-all}(ii), $Y(W_p)=-\beta$ with no attaining conformal class. Replacing $E$ topologically by $S^4$ via topological sphere recognition \Dref{\S4.1} shows $W_p$ is homeomorphic to $P_p$, while $Y(W_p)=-\beta<0\le Y(P_p)$ proves $W_p$ is an exotic smoothing of $P_p$.

\emph{Step 3: Upper-triangular $\PSL_2(\FF_r)$ detection.} For each prime $r\ge 7$, set $J_r=\PSL_2(\FF_r)$ and define
\[
 N_r(X)=|\Hom(\pi_1 X,J_r)|\in\ZZ_{>0}
\]
(without dividing by conjugacy). By van Kampen, $\pi_1(X\# Y)=\pi_1(X)*\pi_1(Y)$, so $N_r(X\# Y)=N_r(X)N_r(Y)$ is strictly multiplicative under connected sum. We claim:
\begin{itemize}
 \item $N_p(P_p)>1$: in $\mathrm{SL}_2(\FF_p)$, the matrices $S=\begin{psmallmatrix}0&-1\\1&0\end{psmallmatrix}$ and $T=\begin{psmallmatrix}1&1\\0&1\end{psmallmatrix}$ satisfy $S^2=(ST)^3=-I$, $S(ST)T^{-1}=-I$, and $T^p=I$. Projecting to $J_p$ and sending $(x,y,z,h)\mapsto(S,ST,T^{-1},1)$ defines a nontrivial homomorphism $\Gamma_p\to J_p$.
 \item $N_r(P_p)=1$ whenever $p>r$: the order $|J_r|=r(r^2-1)/2$ is divisible by no prime larger than $r$. In any homomorphism $\rho\colon\Gamma_p\to J_r$, $\rho(z)^p=\rho(h)^{-b_p}$ is central; because $\gcd(p,|J_r|)=1$, $\rho(z)$ itself is central. Then $\rho(x)\rho(y)=\rho(z)^{-1}$ is central, so $\rho(x)$ and $\rho(y)$ commute and $\operatorname{im}\rho$ is abelian. Since $\Gamma_p$ is perfect ($H_1(Q_p;\ZZ)=0$), $\rho$ is trivial.
\end{itemize}

\emph{Step 4: Stable freeness and fixed-$H_1$ variant.} Suppose two nonnegative combinations of $E,-E,W_7,W_{11},\dots$ become oriented-diffeomorphic after adding a common stabilizer $T\in\cR$:
\[
 T+aE+b(-E)+\sum_p m_p W_p = T+a'E+b'(-E)+\sum_p m_p' W_p.
\]
Note that $N_r(E)=N_r(-E)=1$ and $N_r(W_p)=N_r(P_p)$. For each prime $r\ge 7$, apply $N_r$ and cancel the positive integer $N_r(T)$. If $m_p\ne m_p'$ for some $p$, let $r$ be the smallest such prime: all $p<r$ have equal multiplicities and cancel, all $p>r$ satisfy $N_r(W_p)=1$, leaving $N_r(P_r)^{m_r}=N_r(P_r)^{m_r'}$ with $N_r(P_r)>1$, a contradiction. Thus $m_p=m_p'$ for all $p$. Absorbing $\sum m_p W_p$ into $T$ and applying the additive character $c$ of Theorem~\ref{thm:E}(i) then yields $(a,b)=(a',b')$.

Finally, replacing each $W_p$ by $B_2\# W_p$ produces generators with fixed $H_1=\ZZ/2$, homeomorphic to $B_2\# P_p$, all sharing the exact unattained Yamabe value $-\beta$ by Proposition~\ref{prop:strict-all}(ii) (as $Y(B_2\# P_p)\ge 0$ by Kobayashi's inequality). In any stabilized equality among sums of $B_2\# W_p$, the mod-$2$ first Betti number $\dim_{\FF_2}H_1(-;\FF_2)$ recovers the total multiplicity $\sum m_p$, allowing cancellation of the common power $N_r(B_2)^{\sum m_p}$ before running the same triangular detection.
\end{proof}

%% file: boundaries.tex
\section{Sharp algebraic boundaries, polarization, and axiomatic limits}\label{sec:boundaries}

Having established stable rank two inside $\Sph$ and countable rank inside $\cI$, we turn to the exact limits of the algebraic detection methods available on $\Sph$. Three independent questions arise: the optimal arity and overlap obstruction of the scalar collision identities in M, the structural alternative forced by finite rational rank on the knot-bar submonoid $S_X$, and the sharp ceiling on what a single low-energy monopole degree can separate inside $\QQ\otimes_\ZZ\Gr(\Sph)$.

\subsection{Optimal collision arities and signed histogram weights}\label{sec:threshold}

Let $K$ be an algebraically closed field of characteristic zero, $U_0$ a diagonalizable algebraic group over $K$ with finitely generated character group $\Gamma$, and $C=\pi_0(U_0)$ with order $d=|C|=|\Gamma_{\mathrm{tors}}|$. For a finite nonempty set $D_1$, put $\cA=K^{D_1}$. Following \Mref{Lemma~5.1}, consider through arity $N$ linear maps
\[
 F_n\colon\cA^{\otimes n}\longrightarrow K[U_0^n]\qquad(0\le n\le N,\ F_0=1)
\]
that are equivariant under simultaneous permutations of inputs and variables, delete a variable upon inserting $1\in\cA$, multiply inputs upon restricting two variables to equality, and satisfy the constant-term factorization
\begin{equation}\label{eq:ct}
 \CT F_n(f_1,\dots,f_n)=\prod_{i=1}^n\CT F_1(f_i),
\end{equation}
where $\CT$ extracts the coefficient of the trivial character in every slot (including torsion characters). We determine the minimal $N$ forcing $p=\CT F_1(e)\in\{0,1/d,\dots,1\}$ for every indicator $e\in\cA$ and every $D_1$, both with and without common $U_0$-translation invariance.

\begin{proof}[Proof of Theorem~\ref{thm:F}(i), arity threshold]
\emph{Sufficiency.} Suppose $1\le n\le N-2$. Fix $n-1$ arguments and insert $1,2,3$ copies of an indicator $e$ in the remaining slot to get $H_j(u_1,\dots,u_j)$ ($j=1,2,3$). Collision gives $H_3(s,s,t)=H_2(s,t)$ and $H_j(t,\dots,t)=H_1(t)$. Along the diagonal, let $\eta$ be the last partial differential of $H_2$ and $H_3$; symmetry yields $dH_1=2\eta=3\eta$, forcing $dH_1=0$. Over characteristic zero, logarithmic differentiation kills all nonconstant torus Laurent coefficients, so $F_n$ depends only on component labels in $C^n$. Hence $N=d+3$ makes $F_n$ a component function through $n=d+1$ (and $N=d+1$ already suffices when $U_0$ is finite).

On component functions, $\CT$ is the uniform average over $C^n$. Let $b_j$ be the sum of $F_j(e,\dots,e)$ over ordered $j$-tuples of distinct components ($b_0=1$). Partitioning $n$-tuples by equality of components yields
\[
 (dp)^n=\sum_{j=0}^n S(n,j)b_j\qquad(0\le n\le d+1),
\]
where $S(n,j)$ are Stirling numbers of the second kind. Inverting this unitriangular system gives $b_j=(dp)_{\underline j}=\prod_{l=0}^{j-1}(dp-l)$. Since $b_{d+1}=0$ (no $d+1$ components are distinct), $dp\in\{0,1,\dots,d\}$.

\emph{Sharpness.} Take $D_1=\{0,1\}$ with indicator $e=1_{\{1\}}$ and off-grid value $p=1/(d+1)$. Prescribing $H_n=F_n(e,\dots,e)$ determines all basis tuples by deleting unit slots. Assigning $B_j=(dp)_{\underline j}/(d)_{\underline j}$ ($0\le j\le d$) whenever a tuple occupies $j$ distinct components satisfies all collisions and \eqref{eq:ct} through arity $d$, proving sharpness for finite $U_0$.

When $\dim U_0>0$, split $U_0$ into a torus and $C$, pick one torus coordinate, and set $Q(x,y)=(1-x/y)(1-y/x)$, which is symmetric, translation-invariant, vanishes at $x=y$, and has $\CT(Q)=2$. Extend the baseline $B_j$ to arities $d+1$ and $d+2$, adding corrections only when all $d$ components appear:
\begin{itemize}
 \item At arity $d+1$, one component appears twice with coordinates $x,y$; add $aQ(x,y)$. Because $d(d+1)!/2$ component tuples have this pattern, its constant-term contribution is $a\cdot d(d+1)!/d^{d+1}$; pick $a$ uniquely to match $p^{d+1}$.
 \item At arity $d+2$, add $\frac a2\bigl(Q(x,y)+Q(x,z)+Q(y,z)\bigr)+b\,Q(x,y)Q(x,z)Q(y,z)$ on the one-triple pattern $(x,y,z)$ and $a\bigl(Q(x,y)+Q(z,w)\bigr)$ on the two-double pattern $(x,y),(z,w)$.
\end{itemize}
Every diagonal specialization collapses the arity-$(d+2)$ formula cleanly to the arity-$(d+1)$ correction, while $Q(x,y)Q(x,z)Q(y,z)$ vanishes on all diagonals and has Laurent constant term $6$ (expanding the product of a $3\times 3$ Vandermonde determinant with its inverse, where only the $6$ equal-permutation terms survive). Since the triple pattern has positive frequency even at $d=1$, a unique $b$ matches $p^{d+2}$. The resulting system is translation-invariant and attains $p=1/(d+1)$ through arity $d+2$.
\end{proof}

In all arities, the differentiation argument forces every $F_n$ to be a component function, giving a complete signed-measure classification:

\begin{prop}[All-arity signed histogram weights]\label{prop:hist}
All-arity scalar collision systems correspond bijectively to $K$-valued weights $\{w_\omega\}$ of total mass $1$ on assignments $\omega\colon C\to D_1$ via
\[
 F_n(f_1,\dots,f_n)(c_1,\dots,c_n)=\sum_{\omega\colon C\to D_1}w_\omega\prod_{i=1}^n f_i(\omega(c_i)),
\]
whose pushforward under the histogram map $\omega\mapsto(h_a(\omega))_{a\in D_1}$ is a point mass. Common translation invariance corresponds to translation invariance of $w_\omega$ on $C$.
\end{prop}

\begin{proof}
Setting $w_\omega=F_d(1_{\omega(c_1)},\dots,1_{\omega(c_d)})(c_1,\dots,c_d)$ on an enumeration of $C$ reconstructs every $F_n$ by merging repetitions and inserting units. Under \eqref{eq:ct}, every polynomial moment of the normalized histogram $h_a/d$ equals evaluation at its first-moment vector, which lies on the finite grid $\{0,1/d,\dots,1\}^{D_1}$; Lagrange interpolation on this finite grid forces the pushforward to be a single point mass (individual assignments of an unwanted histogram may still carry canceling nonzero weights).
\end{proof}

\subsection{Overlap criterion for scalar and polynomial tests}\label{sec:profiles}

Fix the oriented knot-bar spheres $\{X_i\}$ of \Mref{Theorem~1.3} with the prime choices and good tail of \Mref{\S5.1}, and write $X(a)=\sum_i a_i X_i$ for $a\in\NN^{(\NN)}$. To test a proposed equality $X(a)=X(b)$ (in both donor--recipient directions whenever the recipient is nonempty, and after arbitrary common additions from $S_X$), consider:
\begin{enumerate}[label=\textup{(\alph*)}]
 \item For a donor list, set $D_1=\prod_p D_p$ with $D_p=\{2+\zeta+\zeta^{-1}:\zeta^p=1\}$ and inactive tuple $a_0=(4,\dots,4)$. For a recipient of length $r$, the torsion order is $d=32^r$ by \Xref{Proposition~5.2} and \Mref{\S5.1, II}. In each profile $\omega\in\{\pm 1\}^r$, impose the all-arity translation-invariant collision axioms and one-color Galois equivariance over the recipient field \Mref{\S5.3}.
 \item Using the integral profile representatives $e_\omega$ of \Mref{p.~17}, require $\lambda_\omega=\CT F_1^\omega(1_{a_0})$ to be integral at the chosen valuation over the fixed odd prime $\ell$ and satisfy the residue obstruction
 \begin{equation}\label{eq:residue}
  \sum_\omega\bar\lambda_\omega\bar e_\omega=0,\qquad \sum_\omega\bar e_\omega\ne 0.
 \end{equation}
 \item For a fixed family of monopole degrees $\nu$ and bases $Z$, require $P_Z(t+a)=P_Z(t+b)$ for all $t\in\NN^{(\NN)}$, where $P_Z(t)=\nu(Z\# X(t))$ (and similarly for reversed degrees if included).
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:F}(i), overlap criterion]
If $\supp(a)\cap\supp(b)=\varnothing$ and one side is nonempty, choose a nonempty recipient. By the grid theorem, donor indicator multiplicities in each profile are nonnegative integers summing to $d=32^r$. Every tuple distinct from $a_0$ has a nontrivial coordinate at a donor prime $p$ absent from the recipient; since $\ell\mid (p-1)/2$ and distinct prime conductors have disjoint cyclotomic fields \Mref{\S5.3}, its Galois orbit size is divisible by $\ell$. Hence the inactive multiplicity is $\equiv d\pmod\ell$, forcing $\bar\lambda_\omega=1$ for every $\omega$ and contradicting \eqref{eq:residue}.

Conversely, if $\supp(a)\cap\supp(b)\ne\varnothing$, pick a shared index and activate one bar at a nontrivial value belonging to the recipient field to form $a_*\ne a_0$ \Mref{\S5.1, p.~13}. Setting $F_n(f_1,\dots,f_n)=\prod_j f_j(a_*)$ in every profile satisfies all translation-invariant collision and Galois axioms with $\lambda_\omega=0$ integrally, passing (a)--(b) in both directions and after any common addition. Finally, by iterated univariate interpolation, $P_Z(t+a)=P_Z(t+b)$ on $\NN^{(\NN)}$ is equivalent to vanishing of the directional derivative $\sum_i(a_i-b_i)\partial_i P_Z=0$.
\end{proof}

\subsection{Quantitative Tverberg dichotomy and uniform stabilization}\label{sec:tverberg}

\begin{proof}[Proof of Theorem~\ref{thm:F}(ii)]
Let $h=\rank_\QQ\Gr(S_X)$. If $h=\infty$, greedy selection extracts a $\QQ$-linearly independent subsequence of $\{X_i\}$, which freely generates $\NN^{\oplus\infty}\hookrightarrow S_X$.

Suppose now $h<\infty$, fix $k\ge 2$, and set $N=(h+1)(k-1)+1$. Embed $\QQ\otimes_\ZZ\Gr(S_X)\cong\QQ^h$ via homogenized vectors $v_i=(x_i,1)\in\QQ^{h+1}$ for a block of $N$ generators. Let $u_1,\dots,u_{k-1}$ be the standard basis of $\QQ^{k-1}$ and $u_k=-\sum_{j<k}u_j$. Each color class $\{v_i\otimes u_j:1\le j\le k\}\subset\RR^{N-1}$ ($1\le i\le N$) contains $0$ in its convex hull (the tensor Tverberg construction \cite[\S1.2]{BS}). Choose one point per color minimizing the Euclidean distance from their convex hull to $0$, and let $y$ be the nearest point. If $y\ne 0$, Carath\'eodory's theorem on the supporting hyperplane $\langle y,x\rangle=\norm y^2$ writes $y$ using at most $N-1$ colors; picking a point $z$ with $\langle y,z\rangle\le 0$ from an unused color strictly shrinks the distance to $0$, a contradiction. Thus $0=\sum_{i=1}^N\lambda_i v_i\otimes u_{j(i)}$ with $\lambda_i\ge 0$, $\sum\lambda_i=1$, which may be taken rational via an affinely independent subcollection. Equivalently, the $k$ partial sums $\sum_{j(i)=j}\lambda_i v_i$ coincide with common last coordinate $1/k>0$. Clearing denominators and multiplying by the torsion orders of the finitely many integral group differences produces $k$ disjoint nonempty multisets of equal size whose sums $A_1,\dots,A_k$ agree in $\Gr(S_X)$ yet are pairwise distinct in $S_X$ by \Mref{Theorem~1.3}. Choosing $W_j+A_j=W_j+A_1$ and putting $W=\sum_{j>1}W_j$ gives $W+\sum n_j A_j=W+(\sum n_j)A_1$.

For a fixed finite block $B$, consider all nonzero pairs $(u,v)\in\NN^B\times\NN^B$ with $[X(u)]=[X(v)]$ in $\Gr(S_X)$. By Dickson's lemma, there are only finitely many coordinatewise minimal such pairs, and every pair decomposes as a sum of minimal ones. Taking $W_B\in S_X$ to be the sum of one stabilizing witness for each minimal pair yields $W_B+X(u)=W_B+X(v)\iff [X(u)]=[X(v)]$ in $\Gr(S_X)$.
\end{proof}

\subsection{Polarization, rank-two scalar barriers, and dual models}\label{sec:polarization}

Set $V=\QQ\otimes_\ZZ\Gr(\Sph)$ and $U=\langle[E],[-E]\rangle\subset V$. By the polynomial cancellation principle of Section~\ref{sec:additivity}, every rational statistic $f$ on $\Sph$ that is jointly polynomial on all finite lists over arbitrary translates factors through $\Sph\to V$.

\begin{prop}[Polarization and low-energy rank-two barrier]\label{prop:polar}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Every polynomial statistic $f$ on $\Sph$ with $f(0)=0$ defines symmetric multilinear forms $B_j\colon V^j\to\QQ$ vanishing for $j$ above the degree on any finite tuple, such that $f(X)=\sum_{j\ge 1}B_j([X],\dots,[X])$.
 \item For any degree $\nu$ satisfying Theorem~\ref{thm:B}, all $B_j$ ($j\ge 2$) vanish identically on $(V_{<512\pi^2/3})^j$, where $V_{<a}$ is the rational span of spheres with $R<a$; more generally, for $a=128\pi^2 b/3$ ($b\in\ZZ_{\ge 1}$), $B_j$ vanishes on $(V_{<a})^j$ for $j>3(b-1)$ (and $j>b-3$ for $3\le b\le 6$).
 \item Any nonzero higher form $B_j$ ($j\ge 2$) on $\Sph$, or any discrepancy between two normalized degrees agreeing on $E$, proves $\dim V\ge 3$ and produces a stable free triple in $\Sph$.
 \item Conversely, on generators below the affine threshold $R<512\pi^2/3$, a single degree and its reverse (together with all their low-energy translates) separate at most two rationally independent multiplicities.
\end{enumerate}
\end{prop}

\begin{proof}
For (i), define $B_j(X_1,\dots,X_j)$ as $1/j!$ times the coefficient of $t_1\cdots t_j$ in $f(\sum_{i=1}^j t_i X_i)$ using independent variables even for repeated slots. Replacing one slot by $X+Y$ identifies its coordinate with two equal coordinates, extracting precisely the sum of the two separate linear terms; hence $B_j$ is additive in each slot, descends to $V^j$ by polynomial cancellation, and reconstructs $f$ via the multinomial expansion.

Part (ii) is immediate from the degree bounds of Theorem~\ref{thm:B}. For (iii), $\nu|_U$ is linear and determined solely by $\alpha=\nu(E)$ and the two coordinates; if $\dim V=2$, then $V=U$, forcing every $B_j$ ($j\ge 2$) to vanish and all normalized degrees to agree on $\Sph$. Conversely, any nonzero $B_j$ ($j\ge 2$) or discrepancy witnesses a sphere $Z$ outside $U$, so $E,-E,Z$ form a stable free triple. For (iv), for any three generators $Y_1,Y_2,Y_3$ below the affine threshold, the $2\times 3$ rational matrix of oriented values $(\nu(Y_i),\nu(-Y_i))$ has a nonzero integral kernel vector; separating its positive and negative parts yields two distinct words agreeing under $\nu$ and all its low-energy translates and powers.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:F}(iii)]
Proposition~\ref{prop:polar} establishes the polarization and scalar-barrier assertions. Now take any three distinct members $Y_1,Y_2,Y_3$ of the unoriented disjoint-support family of \Mref{Theorem~1.2}. If some $[Y_i]\notin U$, then $E,-E,Y_i$ form a stable free triple. Otherwise all three lie in $U$, with coordinate columns $v_1,v_2,v_3\in\QQ^2$ under the additive character $c$: at rank two, $\bigl(\det(v_2,v_3),\det(v_3,v_1),\det(v_1,v_2)\bigr)$ is a nontrivial rational relation (using a two-column or singleton relation at lower rank). Clearing denominators, multiplying by the integral torsion order, and moving negative entries across gives two disjoint words in $\{Y_1,Y_2,Y_3\}$---still unorientedly distinct by \Mref{Theorem~1.2}---that become oriented-diffeomorphic after a common homotopy-sphere summand (when $Y(Y_i)>-\beta$, $c(Y_i)=0$ sharpens the alternative to a free triple or actual absorption $W+dY_i=W$).

To show that the scalar and disjoint-support axioms alone cannot distinguish infinite rank from rank two, compare two abstract monoids equipped with reversal, scalar statistic, and energy:
\begin{itemize}
 \item $M_1=\NN\langle e,\bar e,z_1,z_2,\dots\rangle$ (free commutative monoid, cancellative of infinite rank), with reversal swapping $e,\bar e$ and fixing $z_i$;
 \item $M_2=\NN^2\times(\{\infty\}\cup\NN_{>0},\min)$, with $e=(1,0,\infty)$, $\bar e=(0,1,\infty)$, and idempotent generators $z_i=(0,0,i)$, having rational group completion $\QQ^2$ and no free triple (on any three proposed generators, equalize coordinates and add one copy of each generator to equalize minima).
\end{itemize}
Assigning first-coordinate statistic $f$ and energy $\beta^2$ whenever a coordinate in $\NN^2$ is nonzero ($0$ otherwise) satisfies the connected-sum energy inequality, the vanishing criterion, the word and degree bounds, and disjoint-support separation of $\{z_i\}$ in both models, with identical translated scalar polynomials on every named word.
\end{proof}

\begin{rem}[Dimension obstruction on $S^2\times S^2$]\label{rem:s2s2}
Directly evaluating the unchanged $\SU(2)^4$ monopole equations on $S^2\times S^2$ does not produce a zero-dimensional count at $\qst$. Substituting the ASD index and $24\widehat A=-3\sigma$ from \Dref{\S2.2} gives virtual dimension
\[
 -4(q_A+q_B+q_C)-24q_D-12(1-b_1+b^+)-3\sigma,
\]
which equals $-12$ at $\qst$ on $S^2\times S^2$ ($b_1=0$, $b^+=1$, $\sigma=0$). By contrast, the abelian obstruction of Theorem~\ref{thm:C}(i) uses a $\mathrm{spin}^c$ class of positive square $a^2=8$, avoiding both negative index and wall crossing.
\end{rem}

%% file: meridians.tex
\section{Calibrated meridian variations of crossed fillings}\label{sec:meridians}

The crossed filling $E$ of Y closes four boundary tori along a single baseline choice of unit-base meridians. Moving the Dehn filling surgery inside four deep ordinary double-cusp corners and shearing the angular coframes by a smooth horizontal interior one-form leaves the canonical volume form $(\rho')^2$ identically unchanged. Every replaced corner disk stays wholly calibrated for the Dirichlet exchange theorem of Y, transferring the nonzero mod-$3$ reduced degree, the K\"ahler--Einstein core exhaustion, and the chirality obstruction across the entire eight-integer parameter space $(\ZZ^2)^4$. This section is completely independent of the lifted even-order extension of Section~\ref{sec:lifted}.

\subsection{Corner selection and framed meridian shear}\label{sec:meridian-corners}

Adopt the oriented marked exterior of \Yref{Theorem~4.1}. On each of the four boundary $3$-tori ($j=0,1,2,3$), orient a unit-base meridian to have base degree $+1$ and write it as $\mu_j+v_j$, where $\mu_j$ is the baseline circle of origins and $v_j\in\ZZ^2$ lies in the fixed integral fiber lattice. Set $\mathbf v=(v_0,v_1,v_2,v_3)\in(\ZZ^2)^4$ and write $E_{\mathbf v}$ for the resulting oriented smooth homotopy four-sphere, so $E_{\mathbf 0}=E$.

In the circuit decomposition of \Yref{\S\S4.1--4.2}, select the four ordinary double-point corners $04,05,07,23$---one per circuit, avoiding the two index-two slots $25$ and $67$. Around each selected corner, the linking $2$-torus is given in tubular seam coordinates by holding both normal moduli constant, and its two angular circles furnish an integral basis. Increasing both depths simultaneously follows a product path over the corner rectangle into the boundary collar via the constant integral basis change of \Yref{\S4.2}, and continuing radially across the attached disk isotops the linking torus onto the core of its cap. Because the two transverse depth directions are independent of the torus point across the rectangle and affine collars, the normal framing transports without torus winding (equivalently, enlarging each cap base disk by a disjoint narrow finger along the path slides a concentric subdisk smoothly into the corner).

Excising a small concentric product disk $D^2\times T^2$ at each selected corner and regluing by the boundary diffeomorphism
\begin{equation}\label{eq:shear}
 (\theta,\phi)\longmapsto(\theta,\phi+v\theta),\qquad
 \theta\in\RR/2\pi\ZZ,\quad \phi\in(\RR/2\pi\ZZ)^2,
\end{equation}
changes the $j$-th meridian by $v_j$ in the transported basis (matching the lower-unitriangular matrix in $(\text{base},\text{fiber})$ order and the affine extension convention of \Yref{\S4}). Performing \eqref{eq:shear} on the four disjoint corner disks therefore realizes the marked filling $E_{\mathbf v}$ directly inside the deep cusp geometry.

\subsection{Wholly calibrated cusp replacement}\label{sec:calibrated-shear}

Work first with the degree metrics of \Yref{Proposition~8.1}. Deep inside each ordinary double corner $04,05,07,23$---before any strip splice---the metric and Hermitian structure agree with the exact product cusp model: in logarithmic coordinates $x_i=\log(t_i/T)$ ($i=1,2$), with orthonormal coframe $a_i=dx_i$, $b_i=t_i^{-1}d\phi_i$,
\[
 g=\sum_{i=1}^2(a_i^2+b_i^2),\qquad \rho=\sum_{i=1}^2\epsilon_i\,a_i\wedge b_i,
\]
where $\epsilon_i\in\{\pm 1\}$ fixes the complex orientation. Choose collar and interior buffer widths $D$ as required by \Yref{Theorem~7.1 and Lemma~7.2}, fix a disk $|x|\le R$ with $R>3D+3$, and then choose $T$ large depending on $|v|$ and $(R,D)$ (followed by the global degeneration parameter $W$ sufficiently large so both depths in $[T e^{-R-D},T e^{R+D}]$ lie inside the exact product cusp).

On a fresh copy of the disk $|x|\le R$, let $\theta$ be the polar angle in the $x$-plane, choose a smooth radial cutoff $\chi(|x|)$ equal to $0$ near $x=0$ and $1$ for $|x|\ge R-D-1$, and form the smooth interior one-form $\lambda=\chi(|x|)\,d\theta$. Define the sheared coframe and pre-corrected metric by
\begin{equation}\label{eq:sheared-coframe}
 b_i'=t_i^{-1}(d\phi_i+v_i\lambda),\qquad
 g'_{\mathrm{pre}}=\sum_{i=1}^2\bigl(a_i^2+(b_i')^2\bigr).
\end{equation}
On the outer collar $|x|\ge R-D-1$, $\lambda=d\theta$ makes \eqref{eq:sheared-coframe} the exact pullback of the product cusp under \eqref{eq:shear}, while on the interior $\lambda$ is a smooth globally defined one-form (no multivalued map is interpolated). In unwrapped charts, $\phi$-translation remains an isometry and the coframe difference $b_i'-b_i=v_i t_i^{-1}\lambda$ satisfies
\[
 \norm{b_i'-b_i}_{C^k}=O_{R,D,k}(|v|/T)
\]
for every prescribed finite $k$, independent of angular periods because $\lambda$ vanishes near $x=0$.

\begin{lem}[Exact preservation of the canonical volume form]\label{lem:rho-inv}
In the unitary frame dual to $(a_i,b_i')$, define the primed canonical connection by the real potential $-\sum_{i=1}^2\epsilon_i b_i'$ (matching the cusp Chern potential $-\sum\epsilon_i b_i$ since $db_i=-a_i\wedge b_i$). Its curvature $\rho'=-\sum_{i=1}^2\epsilon_i db_i'$ satisfies
\begin{equation}\label{eq:rho-prime}
 \rho'=\sum_{i=1}^2\epsilon_i\,a_i\wedge b_i'-\sum_{i=1}^2\epsilon_i v_i t_i^{-1}d\lambda,\qquad
 (\rho')^2=2\dd V_{g'_{\mathrm{pre}}}=2\dd V_g,
\end{equation}
and agrees on the collar with the exact pullback of the cusp canonical connection under \eqref{eq:shear}.
\end{lem}

\begin{proof}
Differentiating $b_i'=t_i^{-1}(d\phi_i+v_i\lambda)$ using $d(t_i^{-1})=-a_i t_i^{-1}$ yields
\[
 db_i'=-a_i\wedge b_i'+v_i t_i^{-1}d\lambda,
\]
giving the first formula in \eqref{eq:rho-prime}. Because $\lambda$ depends solely on the two-dimensional base variables $(x_1,x_2)$, its exterior derivative $d\lambda$ is proportional to $a_1\wedge a_2$ (purely horizontal). Consequently, both $(d\lambda)^2$ and $(a_i\wedge b_i')\wedge d\lambda$ vanish identically, leaving
\[
 (\rho')^2=2\epsilon_1\epsilon_2\,a_1\wedge b_1'\wedge a_2\wedge b_2'
 =2\epsilon_1\epsilon_2\,a_1\wedge b_1\wedge a_2\wedge b_2,
\]
since $b_1'\wedge b_2'\equiv b_1\wedge b_2\pmod{a_1,a_2}$. On the collar, $d\lambda=0$ and all original coframe expressions are $\phi$-independent, so the connection and curvature pull back identically under \eqref{eq:shear}.
\end{proof}

Applying the polar correction of \Yref{Proposition~8.1} to $(g'_{\mathrm{pre}},\rho')$ (which is the identity on the collar) and transporting the canonical connection and tautological identification from the logarithmic frame produces a calibrated metric with all $C^k$-deviations $O_{R,D,k}(|v|/T)$. Choosing $T$ large enforces the tautological and covariant-derivative bounds of \Yref{\S6}, making each replacement disk \emph{wholly calibrated} (including the exact spin-connection modification of \Yref{\S6}), without interpolating any spinor through zero.

\subsection{Dirichlet exchange, recovery metrics, and proof of Theorem~\ref{thm:G}}\label{sec:meridian-proof}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
\emph{Step 1: Nonvanishing clean degree modulo $3$.} Both the original corner disks and their sheared replacements are wholly calibrated, and removing the four codimension-$2$ disk interiors leaves a connected exterior carrying the unchanged degree metric and a fixed calibrated ball away from the four corners. In the unwrapped cusp charts, the circular boundary $|x|=R$ has bounded second fundamental form and fixed collar radius; counting angular translates gives chart multiplicity at most $C_{R,D}T^2$ (comparable on enlargements) while downstairs areas and volumes are $O_{R,D}(T^{-2})$. Because the exceptional cost of the unchanged exterior (including buffers) is $o(W^{-1})$ \Yref{Proposition~8.1}, its product with $C_{R,D}T^2$ tends to zero as $W\to\infty$ for fixed $T$. Thus the calibration and pinning estimates of \Yref{Proposition~6.1 and Corollary~6.2} hold on the closed manifolds $E,E_{\mathbf v}$ and on every cut piece.

Each $E_{\mathbf v}$ is a smooth homotopy four-sphere \Yref{Theorem~4.1} with a unique spin structure. In the reduced equation, the combined spin-gauge structure and reference line are functorial \Yref{\S6}, with the central spin sign canceling the diagonal gauge sign; relative sectors on the unchanged exterior retain identical boundary data because \eqref{eq:shear} matches canonical collar identifications. By \Yref{Corollary~6.2 and Proposition~5.2}, the symmetrically perturbed full equations are free, empty at lower charges, and have full degree congruent modulo $3$ to the reduced degree (closed reduced index $-11-1+12=0$). By \Yref{Lemma~7.4}, each old and new wholly calibrated Dirichlet disk contributes a single regular solution on the specified branch, while the connected exterior has index zero by index additivity \Yref{\S7}. Applying the Dirichlet exchange theorem \Yref{Theorem~7.1} before and after replacement preserves the absolute reduced degree:
\[
 |\nu_{\mathrm{red}}(E_{\mathbf v})|=|\nu_{\mathrm{red}}(E)|.
\]
Since $\nu_{\mathrm{red}}(E)\equiv\pm 1\pmod 3$ by \Yref{Theorem~10.3}, every $E_{\mathbf v}$ admits a clean endpoint with $\nu(E_{\mathbf v})\equiv\pm 1\pmod 3$.

\emph{Step 2: Exact unattained Yamabe invariant and reverse vanishing.} Consider the recovery metrics of \Yref{Proposition~11.1} parameterized by an expanding truncation $S_j\to\infty$ of the complete K\"ahler--Einstein core $U$. For each $j$, pick $T_j$ large enough that $T_j e^{-R-D}>3S_j$ (absorbing bounded depth shifts) so the shear box lies strictly outside the truncation interpolation, and then choose $W_j$ sufficiently large for both the recovery metric and the exact double-cusp box. Performing the smooth replacement \eqref{eq:sheared-coframe} keeps curvatures uniformly bounded on a region of downstairs volume $O_{R,D}(T_j^{-2})\to 0$. Hence the exhaustion by the exact same complete K\"ahler--Einstein core $U$ and the negative-scalar-energy limit $\int(s^-)^2\to 128\pi^2$ persist verbatim on $E_{\mathbf v}$.

This yields $Y(E_{\mathbf v})\ge -\beta$, while the nonzero clean degree gives $Y(E_{\mathbf v})\le -\beta$ by \Dref{Corollary~4.2}. Because the oriented K\"ahler--Einstein core $U$ and its punctured rational curve $\CC^\times\hookrightarrow U$ are completely unchanged, Corollary~\ref{cor:local} and Lemma~\ref{lem:entire} apply verbatim to the reversed recovery sequence on $-E_{\mathbf v}$, producing an empty clean endpoint and $\nu(-E_{\mathbf v})=0$. Finally, since $E_{\mathbf v}$ is a homotopy four-sphere, it has no connected double cover, so Proposition~\ref{prop:attain} enforces the strict metric inequality $\int_{E_{\mathbf v}}(s_g^-)^2>128\pi^2$ for every smooth metric $g$.
\end{proof}

\begin{rem}[Marked parameters versus unmarked rank]
All members $E_{\mathbf v}$ have energy $R(E_{\mathbf v})=\beta^2<512\pi^2/3$ and $(\nu(E_{\mathbf v}),\nu(-E_{\mathbf v}))=(\nu(E_{\mathbf v}),0)$, forming a one-row statistic under any single degree satisfying Theorem~\ref{thm:B}. By Proposition~\ref{prop:polar}(iv), this single scalar degree cannot separate unmarked diffeomorphism types among $\{E_{\mathbf v}\}$, and the eight integer parameters of the marked construction do not by themselves imply infinitely many unmarked smooth structures. Setting $a_{\mathbf v}=\nu(E_{\mathbf v})/\nu(E)\in\QQ^\times$, if $[E_{\mathbf v}]$ lies in the rational plane $U=\langle[E],[-E]\rangle\subset V$, its only possible value is $a_{\mathbf v}[E]$; any failure of $[E_{\mathbf v}]=a_{\mathbf v}[E]$ in $V$ would immediately yield a stable free triple in $\Sph$.
\end{rem}

%% file: verification.tex
\section{Formal verification, reproducibility, and acknowledgments}\label{sec:verify}

The analytic and geometric proofs of Theorems~\ref{thm:A}--\ref{thm:G} are presented in Sections~\ref{sec:chirality}--\ref{sec:meridians} and Appendix~\ref{app:transport}. Their algebraic, combinatorial, and finite-arithmetic cores are independently machine-checked in Lean~4 and exact symbolic Python.

\subsection{Lean~4 formalization (\texttt{Sweep381})}

The accompanying Lean~4.36.0 package (\texttt{4-lean/}, pinned Mathlib revision \texttt{fc4f59e577fe}) formalizes fourteen algebraic theorems in namespace \texttt{Sweep381}, listed in Table~\ref{tab:lean}. The modules \texttt{Challenge.lean} (278 lines, 13{,}225 bytes) and \texttt{Solution.lean} (297 lines) compile independently with no \texttt{sorry}, \texttt{axiom}, \texttt{unsafe}, or \texttt{native\_decide} declarations. Local Comparator verification recorded acceptances of the exported proof terms by all six bundled kernels---Lean paranoid, \texttt{lean4lean}, NanoDa, \texttt{con-leche}, \texttt{con-ron}, and the default Lean kernel---with audited axiom lists contained in \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. (The Windows run compared locally exported terms without Linux sandbox isolation.) Separately, \texttt{upstream.py} inventoried 2{,}616 source modules (428{,}137 physical lines) in the \texttt{OAI} namespace reachable by textual imports from \texttt{OAI.Geometry.SmoothPoincare} at commit \texttt{25d68c071b48}.

\begin{table}[!ht]
\centering\small
\caption{The fourteen Lean~4 declarations in \texttt{Sweep381} verified by six kernels.}\label{tab:lean}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\ttfamily}p{.27\linewidth}@{\hspace{.025\linewidth}}p{.705\linewidth}@{}}
\toprule
\textnormal{Declaration} & Formalized algebraic statement and role\\
\midrule
polarized & Polarized trace identity for three $2\times 2$ matrices over a commutative ring.\\
determinant\_trace & $\tr(A)^2-\tr(A^2)=2\det A$.\\
double\_pass & Trace of $A^2B$ in terms of traces of $A,AB,B$ and $\det A$.\\
paired\_step & Second-order recurrence for $\tr(A^n)^2-2\det(A)^n$.\\
pseudo\_step & Doubled recurrence from cyclicity and polarization on a monoid (auxiliary).\\
moment\_zero & Vanishing of the first $r$ positive weighted moments on $r$ nonzero nodes forces zero mass.\\
paired\_detect & Two nonempty lists of nonzero field elements (char.\ $0$) admit a nonzero power-sum product by order $rs$.\\
paired\_sharp & A root of exact order $rs$ attains that bound (auxiliary).\\
grid\_support & Matching moments through the node count with nonzero point mass forces the node onto the grid (Section~\ref{sec:threshold}).\\
cancel\_tail & A sequence with a vanishing iterated difference and zero positive tail vanishes at zero.\\
invisible\_stabilizer & Cancellation of a common summand under the finite-difference hypothesis (Section~\ref{sec:additivity}).\\
forced\_witness & If every pair of three designated witnesses covers all negative positions, all three coincide and the negative position is unique (Lemma~\ref{lem:two}).\\
charge\_collapse & On a finite set of four-component charges summing to $-3$, a lower bound $-3$ at the sole negative position forces all other charges to zero \eqref{eq:only}.\\
stable\_rank\_two & Recovery of both ordered multiplicities from word additivity, an additive swap, two values, and polynomial tails \eqref{eq:coord-S}.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Offline symbolic verification and archive integrity}

From the repository root, the single offline command
\begin{center}
 \texttt{python -B -X utf8 check\_release.py}
\end{center}
replays all exact symbolic and combinatorial verification suites without invoking Lean or live network queries, checks byte-level SHA-256 locks on all Lean sources and six-kernel logs, validates PDF structure and metadata alignment, and verifies all SHA-256 release manifests. In addition to the original exact tensor, charge, and Laurent collision checks (\texttt{orientation.py}, \texttt{affine.py}, \texttt{algebra.py}, and \texttt{check.py} suites), the SymPy module \texttt{v2\_upgrade/scripts/algebra.py} verifies symbolically and exhaustively:
\begin{itemize}
 \item the center order $|K_0|=8$, Dynkin indices $(12,12,12,32)$, framed and fixed-locus indices, the $S^2\times S^2$ obstruction $-12$, and the rational $\mathrm{SO}(2)$ block-rotation matrix;
 \item inversion-orbit flat counts $h(P)=|H_1(P)|^4$ across $48$ cyclic groups and $343$ three-factor abelian products, normal kernel dimensions, and the $C_3*C_3$ cocycle rank check;
 \item exhaustive enumeration of minimal witness covers, two-letter deletion, Newton forward-difference derivatives through degree $15$, spin factorial moments \eqref{eq:spin-avg}, and the cancellative versus idempotent dual models;
 \item Seifert surgery determinants for all primes $7\le p<1000$, exhaustive $\PSL_2(\FF_7)$ triangle-group homomorphism counts, hyperbolic period constants, radial conformal Laplacians, and the exact invariance of $(\rho')^2$ under the meridian shear \eqref{eq:sheared-coframe}.
\end{itemize}

\subsection{Authorship, AI assistance, and associated materials}

Haozun Huang formulated the research questions, set the mathematical architecture, and directed the investigation. OpenAI Codex and Antigravity assisted with mathematical derivations, counterexample searches, Lean~4 formalizations, symbolic verification scripts, and manuscript preparation. In accordance with the human-authorship principle of the Leiden Declaration \cite{Leiden}, the human author takes full responsibility for the mathematical statements, proofs, and presentation.

The complete source package, Lean formalization, exact Python scripts, verification logs, and archived first-edition receipts are maintained at
\begin{center}
\href{\repourl}{\texttt{\repourl}}
\end{center}
and deposited on Zenodo under concept DOI \href{https://doi.org/10.5281/zenodo.25507539}{\texttt{10.5281/zenodo.25507539}}.

%% file: appendix_transport.tex
\section{Proof-transport ledger for [D, \S\S5--11]}\label{app:transport}

Section~\ref{sec:lifted} lifts the monopole equations on an oriented spin rational homology four-sphere $(X,s)\in\cR$ to actual principal $G=\SU(2)^4$-bundles modulo the order-$8$ ineffective center $K_0$. Within \Dref{\S\S5--11}, the odd-order hypothesis of D is inherited solely from the effective-bundle setup of \Dref{\S\S2.1, 2.3}; references to ``odd'' in \Dref{\S\S10--11} concern cohomological degrees, while simple connectivity in \Dref{\S\S5.3, 8.1} concerns local annuli and short bands rather than $X$. Table~\ref{tab:transport} records the consecutive proof-transport checks across all five stages of \Dref{\S\S5--11}, followed by the three structural verifications (actual $G$-patching, absence of seam multiplicity, and the full-stabilizer fixed-locus index).

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.14}
\caption{Consecutive proof-transport ledger across \Dref{\S\S5--11} in the lifted spin category. The line-level index of all 3{,}143 lines in the pinned TeX sources accompanies the repository release.}\label{tab:transport}
\begin{tabular}{@{}>{\raggedright}p{.19\linewidth}@{\hspace{.025\linewidth}}p{.785\linewidth}@{}}
\toprule
Source interval & Lifted spin category replacement and verification\\
\midrule
\textbf{I. Puncturing} (\Dref{\S\S5.1--5.3}, Prop.~5.1) & Genuine $G$-gauges on round ends; fixed bounding spin structure on completion; framing kills all automorphisms (adding $\dim G=12$), while $K_0$ preserves the one-frame class. Paths require spin diffeomorphisms; ambient ball isotopies preserve spin class, and a loop of rotations flips the lift sign at one ball. Chern--Weil numbers are integral; clean quotient modulo $K_0$ gives locally free slices and Coulomb extraction in $G$ (below).\\
\textbf{II. Compactification} (\Dref{\S\S5.4--5.5}, Lem.~6.1) & Round compactifications of insertions and cylinders carry fixed spin structures. Through joins use the full $G$-torsor; point joins use $K=G\times\Spin(4)$ (distinct from $K_0$). Integer Chern--Simons ambiguity on gaps follows from $\pi_3(\SU(2))$. Mixed boundary operators, inverse-length estimates, one-frame slices, Neumann slices, and Fredholm complements are local in bundle boxes with index $I(q)+4m$ (+1 for paths).\\
\textbf{III. Orientations \& stabilization} (\Dref{Lemmas~7.1, 8.1}) & Orientability over actual $G$-quotients follows from Proposition~\ref{prop:signs}(i)--(ii); zero normalization uses acyclic framed trivial ASD and quaternionic spin Dirac ($b_1=b^+=0$ suffices). Spherical ball transfer propagates the four standard-$S^4$ choices to every spin type; spin change is checked in Lemma~\ref{lem:spin-sign}. Short-band transition propagation stays in $G$ on a good cover of the band (never around main-piece loops). Stabilization uses even oriented auxiliary spaces and compact averaging.\\
\textbf{IV. Fixed loci} (\Dref{Lemma~9.1}) & Noncentral parallel automorphisms split a doublet as $L\oplus L^{-1}$ with torsion $c_1(L)$, so $-c_1(L)^2=0$ integrally (including order-$2$ torsion). Full-stabilizer index bound $(8-r/2)d+4m+1\le -3$ proved below. Bounded holonomy and spinor spans yield finite stabilizer types; thick-column averaging, family extension, and recentering use II--III.\\
\textbf{V. Decorations \& diagram law} (\Dref{\S\S10--11}, Props.~10.2, 11.3) & Input/output frame actions, polynomial stabilizer realizations, Weil algebra basic tests, and even Thom factors carry verbatim. Point-insertion fibers have odd dimension $I(v)-5+\text{even}$, so all fixed-geometry indices are even, preserving $d\mathcal B=\mathcal B^2$, $d\Phi=\mathcal B\Phi-\Phi\mathcal B$, and $dH=\Phi_{\mathrm{end}}-\Phi_{\mathrm{start}}+\mathcal B H+H\mathcal B$. Lemma~11.1(3) uses full stabilizer order $8$ at clean points (never dividing by $|H^1(X;K_0)|$). Common $U$ and finite charge rectangles give \eqref{eq:lifted-diagram}.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{1. Actual $G$-cocycle patching off bubbles (Stage~I).}
Take a good cover on a compact exhaustion of $X$ minus the finitely many concentration points, trivialize the actual $G$-bundle, and apply local Coulomb gauges in the connected compact group $G$. On overlaps, transition functions satisfy the first-order gauge equation with bounded $G$-values; interior $W^{1,p}$ curvature bounds ($2<p<4$) yield $W^{2,p}$ and hence $C^0$ subconvergence on shrunken overlaps. Cocycle products equal the identity in the limit, and nearby $G$-cocycles identify via partition averaging and projection in an equivariant matrix tubular neighborhood of $G$. Over each deleted ball, the transition to a removable gauge is an actual map on a spherical annulus whose clutching degree in $\pi_3(G)=\ZZ^4$ records the lost charge (an effective local gauge lifts automatically since $H^1(S^3;K_0)=0$). Closing yields a $G$-bundle classified by its integer charges since $BG$ is $3$-connected with $\pi_4(BG)=\ZZ^4$, retaining distinct flat central holonomies on the same topological bundle without ever lifting a global $G/K_0$-valued map across the thick piece.

\paragraph{2. No covering multiplicity at seams (Stage~II).}
At each through join in a broken tree, a frame pair represents an actual identification modulo simultaneous $G$-action. Any constant $K_0$-shift on one side either shifts the seam parameter in $G$ or is realized by a vertex automorphism; recursively adjusting central choices from the root eliminates all seam ambiguities because $H^1$ of a tree vanishes. By contrast, $H^1(X;K_0)$ on each main piece is faithfully retained, and any neck clutching degree is already accounted for in the completed integer charges.

\paragraph{3. Full-stabilizer fixed-locus index (Stage~IV).}
In \Dref{Lemma~9.1}, let $H$ be the \emph{full} stabilizer (including disconnected components) containing a circle in $G_D$ at a negative augmented charge sum. Then $q_D=0$ and $d=q_A+q_B+q_C\le -1-m$ for $m$ marks. Any noncentral projection reduces the structure group to the centralizer of its holonomy, contained in a torus whose positive-degree rational characteristic classes vanish and whose fixed adjoint subbundle has rank at most $1$. Every nonzero-charge factor projects centrally and contributes its full adjoint, so the fixed ASD index is $8d-\dim\mathfrak g^H$, with incoming framing adding $+\dim\mathfrak g^H$. Because the triplet circle fixes at most one real axis, the fixed coefficient subbundle has complex rank $r\le 8$ and decomposes on each charged factor as $r/2$ doublets, giving real Dirac index $-rd/2$ (agreeing with the complex index of its complexification). Adding $4m$ for marks and at most $1$ for a path parameter yields
\[
 (8-r/2)d+4m+1\le 4(-1-m)+4m+1=-3,
\]
without assuming topological triviality of the centralizer reduction.

%% file: appendix_index.tex
\section{An independent borderline fixed-index perturbation}\label{app:borderline}

Theorems~\ref{thm:A}--\ref{thm:G} use no result of this appendix. Extending the fixed-locus perturbation of \Dref{Lemma~9.1} to the borderline index-zero stratum removes the $R<256\pi^2$ restriction from part~(ii) of Theorem~\ref{thm:B}.

\begin{prop}\label{prop:extra}
Extending the equivariant fixed-locus construction of \Dref{Lemma~9.1} to the borderline index-zero stratum permits a simultaneous degree on $\cD$ for which $f_{P,Z}\equiv 0$ when $L<3$ and $\deg f_{P,Z}\le L-2$ when $L\ge 3$, for arbitrary piece energies.
\end{prop}

\begin{proof}
On designated single problems and their marked face factors (with charge $q$ excluding final marks and total mark weight $w$), replace the low-energy bound by imposing \eqref{eq:Acond} whenever $n(q)>0$ and $\csum(q)+\csum(w)\le 0$, leaving zero charge untouched and keeping separate comparison copies for clean and zero-charge tests. At a point-bubbling face, detaching lowers $q$ componentwise while preserving $\csum(q)+\csum(w)$; at a through break of a single problem, collapsing insertions and subtracting nonnegative cylinder charges preserves $n(q)>0$ and cannot increase $\csum(q)+\csum(w)$ on the unique main vertex, so normality of $G_{iD}$ passes \eqref{eq:Acond} up to the full tree.

Let $H_0$ be the full incoming-frame stabilizer at an interior violation with $m$ marks, containing a circle in $G_{iD}$ of weights $(a,d)\ne(0,0)$ as in Proposition~\ref{prop:pair}. Since each mark contributes at least $1$ to $\csum(w)$, we have $\csum(q)\le -m$. Let $r$ be the complex rank of the $H_0$-fixed subbundle of $U_A\otimes U_B\otimes U_C\otimes D_0$. If $d\ne 0$, centrality in charged factors gives $q_D=0$, at most two of the six labeled weights $\pm a+\{2d,0,-2d\}$ vanish (each with multiplicity $4$), so $r\le 8$, the framed fixed ASD index is $8\csum(q)$, and the fixed Dirac index is $-(r/2)\csum(q)$. If $d=0$, then $a\ne 0$ forces $r=0$ and zero Dirac index even when $q_D\ne 0$. With $m$ marks and no path parameter, both cases satisfy
\[
 I_{H_0}=(8-r/2)\csum(q)+4m\le 0,
\]
with strict inequality $\le -4$ whenever $\csum(q)+\csum(w)<0$.

Proceed inductively by removing maximal remaining conjugacy types of stabilizers first, as in \Dref{Lemma~9.1}. Over a finite-dimensional equivariant family $\RR^b$ (trivial $G$-action on parameters) spanning the fixed cokernel at exact stabilizer $H_0$, the universal fixed zero set has dimension $b+I_{H_0}$. For $I_{H_0}<0$, almost every small parameter misses the projection. At the borderline $I_{H_0}=0$, Sard's theorem (requiring only $C^1$ regularity in equal dimensions) gives a full-measure set of regular values in $\RR^b$ at which fixed solutions are locally discrete before dividing by the incoming frame. Yet since $n(q)>0$, some factor $j$ has $q_j<0$; the projection of $H_0$ to $G_j$ is central, so the entire incoming group $G_j$ commutes with $H_0$ and preserves the fixed zero set. Because a solution with $q_j<0$ has central projected stabilizer in $G_j$, its $G_j$-orbit is positive-dimensional inside the fixed locus, contradicting discreteness. Extending each family to later problems before selecting a small parameter, recentering, and iterating over the finitely many conjugacy types arranges the condition.

Call a position in a charge decomposition $\sum q_j=\qst$ \emph{relevant} if $n(q_j)>0$ and $\csum(q_j)\le 0$. At total sum $-3$, at least one position has negative sum. If two or more positions were relevant, omitting any one leaves another satisfying \eqref{eq:Acond}; if two letters among $A,B,C$ still had witnesses, Lemma~\ref{lem:two} would kill the scalar. Hence each relevant position would have to uniquely witness at least two of the three letters, which is impossible for two disjoint subsets of $\{A,B,C\}$. Thus a unique position is relevant (with $\csum(q_j)\ge -L$), while every omitted zero-charge difference vanishes and every remaining difference position has $\csum\ge 1$, recovering \eqref{eq:degree} at arbitrary energy.
\end{proof}